\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hmargin=1.02in,top=0.92in,bottom=1.01in,footskip=0.4in]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{booktabs,tabularx,float}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[table]{hypcap}

\makeatletter
\newcommand*{\nav@tall}[2]{%
  \ifnum\value{equation}=\getrefnumber{#1}\relax
    \setlength{\HyperRaiseLinkLength}{#2}%
  \fi}
\AddToHook{env/equation/begin}{%
  \let\nav@raise\Hy@raisedlink
  \renewcommand*{\Hy@raisedlink}[1]{\nav@raise{\kern-6bp#1\kern6bp}}%
  \renewcommand*{\HyperRaiseLinkHook}{%
    \nav@tall{cycle}{42bp}\nav@tall{payment}{44bp}%
    \nav@tall{coefarrays}{50bp}\nav@tall{score}{34bp}}}
\makeatother

\definecolor{linkblue}{HTML}{16376A}
\hypersetup{
  pdftitle={One nonlinear bit versus complete linear reports in entanglement distillation},
  pdfauthor={Chris Hadad},
  pdfkeywords={entanglement distillation, amplitude damping, quantum information,
               syndromes, feedback},
  colorlinks=true, linkcolor=linkblue, citecolor=linkblue, urlcolor=linkblue
}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\DeclareRobustCommand{\code}[1]{{\small\ttfamily #1}}
\title{One nonlinear bit versus complete linear reports\\
       in entanglement distillation}
\author{Chris Hadad\thanks{%
  OpenAI Codex developed the arguments and protocols, wrote the verification
  programs and drafted the paper under the author's direction. The checks are
  internal and AI-assisted. See
  \hyperref[disclosure]{Author contributions and AI use disclosure}.}}
\date{\normalsize 19 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Can a receiver help a sender choose a measurement without destroying too much
entanglement? We consider five-site blocks in which one of two excitations survives
amplitude damping. The receiver makes a joint diagonal measurement of the surviving
sites. The sender then announces a bipartition separating the two occupied sites in each
block. If the sender chooses first, the optimal yield on $n$ saved blocks is $n B$ nats,
where $B=\frac{1}{2}\ln 6$. Measuring a complete linear syndrome of rank $r$ over
$\mathbb{F}_5$ leaves at most $n B-0.18r$ nats, even with arbitrary joint preparation. A
deterministic nonlinear bit can exceed $n B$ on a finite collection. A stochastic bit
already suffices on three blocks. The certified gains are small. In two conversions to
channel rates, every binary report in this order falls uniformly short of the leading
high-loss coefficient of three-rail encoding. The proofs combine entropy bounds with
finite calculations using directed rounding.
\end{abstract}

\section{Introduction}\label{intro}

Alice sends two excitations. Bob learns that one arrived. If he measures its position,
he destroys the coherence between possible arrival sites. If he says nothing, Alice must
decide how to process the two occupied sites without knowing which one survived. Can Bob
extract just enough information to improve the joint yield?

The distinction is visible even in a pure state with three equal Schmidt weights.
Suppose Bob's labels are $0,1,2$. Testing whether the label is $2$ leaves a Bell pair
with probability $\frac{2}{3}$. Reading the label and then reporting the same bit leaves
a product state in every branch. Such a state occurs in our experiment when the occupied
pairs are $\{0,4\},\{1,4\},\{2,4\}$ with equal weights and the lost site is $4$. This
example singles out one loss. A rate comparison has to include every loss, both values
of the bit and the best protocol that omits the test altogether.

We study the weight-two encoding of Abdelhadi, Jochym-O'Connor, Siddhu and
Smolin~\cite{r1}. On each saved block Alice holds a coherent label of an unordered pair,
Bob holds the surviving site and the environment holds the other site. Alice can prepare
any joint law on the pairs. Bob makes one measurement, with a single nonnegative
diagonal operator per announced result. Alice replies with separating cuts of the sites,
possibly chosen stochastically and jointly. From this point the laboratories may distill
collectively by local operations and classical communication (LOCC)~\cite{r2}.

\subsection{Results}

Write $Y$ for the total yield in nats on $n$ blocks. If Alice chooses her cuts first,
each endpoint is equally likely to survive. Splitting the sites into groups of two and
three gives the best mean log size, $B=\frac{1}{2}\ln 6$. Uniform crossing pairs attain
this benchmark.

\begin{enumerate}
  \item \textbf{Complete linear reports cost entanglement} (Theorem 1). Identify the
  five sites at each position with $\mathbb{F}_5$ in any fixed order. If Bob measures
  the entire output of a rank-$r$ linear map, then $Y \leq n B-0.18r$. Each constraint
  narrows the survivor set and can help Alice predict which endpoint to put on the
  larger side. We bound both effects on the same columns.
  \item \textbf{One nonlinear bit can help} (Theorem 2). A binary projection on
  \mbox{$93\,600\,000\,000$} saved blocks gives $Y>n B+1.08 \cdot 10^{-13}$ nats. This
  gain is for the whole collection. Bob tests a threshold without measuring the scores
  entering it. On the very same preparation, omitting his measurement attains $n B$.
  Section~\ref{weak} shows how a weak two-outcome measurement already gives a gain on
  three blocks.
  \item \textbf{A bit has a uniform limit} (Theorem 3). Even with stochastic reporting
  and arbitrary joint preparation, $\frac{Y}{n}<\ln(\frac{5}{2})-\frac{1}{1250}$. The
  second benchmark is $c=\frac{5}{6}\ln 3$ nats per saved block. This is what two
  constructions using the saved states need to match three rails to first order at high
  loss. The upper bound is strictly below $c$.
\end{enumerate}

Here ``one bit'' counts only Bob's first measurement outcome after preparation. The
laboratories exchange other messages. The identity map on Bob's labels is linear, so
every binary decision can be computed from a syndrome. Which observable is measured
matters. Measuring a function directly can preserve coherence that measuring the
syndrome and erasing part of the record would destroy.

\subsection{Relation to earlier work}

Abdelhadi et al.~\cite{r1} give the weight-one benchmark and study how to use a single
surviving excitation in a weight-two code. Pirandola~\cite{r3} gives a sector bound and
exact assisted capacities under separable operations and under operations that
completely preserve positivity of the partial transpose. His reduction of ordinary
two-way transmission to distillation of identical probe outputs, and the general channel
formula of Singh and Wilde~\cite{r4}, still allow joint distillation on arbitrarily many
outputs. The bounds here concern one measurement order after the excitation count. They
leave the ordinary two-way capacity open.

Czechlewski et al.~\cite{r5} use weight projections in purification. Li et al.~\cite{r6}
use a two-label projection on a qutrit to preserve a Bell component. Their separation
concerns stabilizer operations. Our linear bound permits arbitrary separating replies
and terminal LOCC and gives no general stabilizer converse~\cite{r7}. Liu, Yu and
Qiao~\cite{r8} study loss of distillable entanglement on discarding a bit. In our
comparison the two measurements produce different quantum states before any record is
discarded.

The earlier extended preprint~\cite{r9} also studies larger alphabets. Here we give the
three one-bit and linear results with their proofs, a worked three-block example and a
smaller set of computational dependencies. The larger-alphabet converses play no role.

\section{Ordered distillation after a count measurement}\label{model}

\subsection{State and instruments}

Write $v$ for the survival probability of an excitation. A qubit amplitude-damping
channel has Kraus operators
\begin{equation}\label{channel}
  K_0 = \operatorname{diag}(1,\sqrt{v}), \quad
  K_1 = \sqrt{1-v}\,\ket{0}\bra{1}.
\end{equation}
Alice sends five qubits through independent copies of this channel. She prepares the
equal superposition of the ten weight-two occupations, retaining an orthogonal label of
each occupied pair. Bob measures the total excitation number. The probabilities of
counts zero, one and two are $(1-v)^2$, $2v(1-v)$ and $v^2$. Conditional on count one,
the joint purification is
\begin{equation}\label{state}
  \ket{\psi} = \frac{1}{\sqrt{20}}
    \sum_{x \neq e} \ket{\{x,e\}}_A \ket{x}_B \ket{e}_E .
\end{equation}
Here $x,e \in \{0,1,2,3,4\}$ are the surviving and lost sites, respectively. The
environment is inaccessible. We allow ideal local instruments, free two-way classical
communication and no initially shared entanglement.

A \emph{flag} denotes one saved copy of Eq.~\eqref{state}, including the two
laboratories' quantum registers. Collect $n$ such flags in public order. Write
$A=(A_1,\ldots,A_n)$ for the word of occupied pairs, $X$ for the survivor word and $E$
for the opposite word. These letters also label basis states. Treating squared
amplitudes as probabilities below does not entail measuring the basis labels.

\textbf{Preparation.} We allow any joint law $p$ on the pair words. This freedom can be
implemented without postselection. For a tuple $g$ of $n$ permutations of the five
sites, Alice uses a diagonal Kraus operator with entry
\begin{equation}\label{prep}
  \sqrt{\frac{10^n p(g^{-1}a)}{120^n}}
\end{equation}
at $a$ and announces $g$. Twelve permutations take a given pair to a specified pair.
Thus the squared entries sum to one for every $a$, and each $g$ occurs with probability
$120^{-n}$. Relabel both laboratories by $g^{-1}$ and change the summation index on $E$.
Given $A=a$, each of the $2^n$ orientations of the pairs is now equally likely. The
resulting law covers correlated preparations and zeros in $p$.

\textbf{Measurements.} Bob first announces $S=s$ with one diagonal operator of entry
$\sqrt{b_s(x)}$ on $x$. Alice replies with $R=r$ by a diagonal operator of entry
$\sqrt{q_s(r \mid a)}$ on $a$. The reply specifies one bipartition, called a cut, at
each position. Its two sides must separate the occupied endpoints. They may have sizes
one and four or two and three. A reply may include additional public labels. Both
alphabets are finite and both kernels may act jointly across all positions. They obey
\begin{equation}
  \sum_s b_s(x) = 1, \quad
  \sum_r q_s(r \mid a) = 1
\end{equation}
for every $x$ and every $a,s$, respectively, even on unused inputs. Each outcome uses a
single nonnegative square root. Known local phases may be undone. Any work registers
used to compute a coarse decision are uncomputed coherently, so that they keep no record
of a finer result.

At fixed public preparation, the joint probabilities on the compatible histories are
\begin{equation}\label{weights}
  P(a,x,e,s,r) = p(a)2^{-n} b_s(x) q_s(r \mid a), \quad
  a_i = \{x_i,e_i\}, \quad x_i \neq e_i .
\end{equation}
The separate normalizations give completeness even on incompatible pairs of laboratory
labels. In particular, the reply rule cannot depend on the orientation after fixing
$a,s$. A branch rejected with zero credit can be completed by a legal separating reply
for purposes of an upper bound.

\subsection{Distillable entanglement of the flagged output}

All logarithms are natural unless a base is indicated. Write $H$ for Shannon entropy in
nats, $h$ for binary entropy and $D$ for relative entropy. The yield $Y$ of a fixed
protocol is the asymptotic distillable entanglement per collection of $n$ flags, on
independent repetitions with the public records available to both parties. In ebits this
is $\frac{Y}{\ln 2}$.

\begin{proposition}
The yield left by the two measurements is exactly
\begin{equation}\label{entropy}
  Y = H(X \mid E,S,R).
\end{equation}
Collective processing of the repetitions is allowed.
\end{proposition}

\begin{proof}
At fixed $e,s,r$, every survivor belongs to the side of its cut opposite to $e_i$. Bob
can project onto and announce this word of sides without disturbing the pure component
indexed by $e$. Alice can now extract the opposite endpoints of her pairs and read only
this word, which equals $e$. No access to the environment is needed. In this row,
different $x$ give different basis labels at each end. Its Schmidt probabilities are the
normalized weights in Eq.~\eqref{weights}. Sorting the rows by their classical labels
and applying pure-state concentration~\cite{r10} attains their mean entropy.

For the converse, give both laboratories a classical copy of the loss word. This
extension can only increase the available yield. For each row, dephase the pure state in
its Schmidt basis, retaining the row probabilities. The resulting comparison state is
separable. The relative entropy from the true extended state to this state equals the
mean row entropy $Y$, hence equals $k Y$ for the two product states on $k$ repetitions.

On terminal branch $j$, let $p_j$ be the true probability, $d_j$ the target Schmidt rank
and $f_j$ the expectation of the maximally entangled target projector. The projector's
expectation on a separable state is at most $\frac{1}{d_j}$ by Cauchy--Schwarz on
product vectors. Apply data processing~\cite{r11} to the terminal operation, the branch
label and the binary target test. The divergence between branch laws is nonnegative, and
the binary divergence on each branch is at least $f_j\ln d_j-h(f_j)$. Thus
\begin{equation}\label{fidelity}
  \sum_j p_j \bigl(f_j \ln d_j - h(f_j)\bigr) \leq k Y .
\end{equation}
A failure may be assigned a rank-one target, or a fixed fallback state when the target
is fixed. This gives the upper bound for fixed output size with vanishing error. For
variable ranks it suffices that $\sum_j p_j(1-f_j)\ln d_j=o(k)$ for fixed $n$. This
follows from vanishing mean infidelity and a uniform $O(k)$ bound on the log ranks.
\end{proof}

The asymptotic upper bound also follows by applying Theorem 3.7 of Leditzky, Datta and
Smith~\cite{r12} to the decomposition into pure rows, since every bipartite pure state
is maximally correlated in its Schmidt bases. The direct argument gives the
finite-overlap estimate in Eq.~\eqref{fidelity}. Attainment here uses the separating
cuts to recover the loss row locally.

\subsection{Early choice and the two rate comparisons}\label{rates}

For an early choice, Alice uses the pairs and local randomness to choose her cuts before
Bob measures. Drop $S$ and any extra reply labels in Eq.~\eqref{entropy}, which can only
increase the entropy. Given the cuts and the loss, the survivor word lies in the
Cartesian product of the opposite sides. We call such a product a \emph{box}. Before the
report the orientations of each pair remain equiprobable given the pairs and the early
cuts. At a cut of sizes $m,5-m$, the mean log side size is at most
\begin{equation}\label{early}
  \frac{1}{2} \ln\bigl(m(5-m)\bigr) \leq B, \quad
  B = \frac{1}{2} \ln 6 .
\end{equation}
Summing bounds the entropy by $n B$. A fixed cut of sizes two and three at each position
with independent uniform crossing pairs gives uniform loss rows on their boxes and
attains $n B$ when Bob stays silent. This benchmark includes optimization over $p$. On a
particular input, for example a single known pair word, even silence can leave zero
entanglement.

Let $y=\frac{Y}{n\ln 2}$ denote ebits per saved flag. In the direct construction, count
zero earns nothing and count two leaves a maximally entangled state of rank ten. The
rate per channel use is
\begin{equation}\label{direct}
  R_5(v) = \frac{2v(1-v)y + v^2 \log_2 10}{5}.
\end{equation}

A second conversion starts with three excitations on eight sites, again with uniform
coherent labels. We credit only the count-one branch of probability $3v(1-v)^2$. There
Alice designates a triple of sites containing exactly one of the three occupied sites.
Use one positive diagonal filter for each designation, with squared entry $\frac{1}{30}$
on a compatible occupation and zero otherwise. There are $3\binom{5}{2}=30$ choices at
every input. Within this branch the designated site and the complementary pair of
occupied sites have uniform product amplitudes. Bob projects onto the designated triple
or its complement. In the former case the other pair factors out, leaving a perfect
qutrit, and in the latter the designated lost label factors out, leaving
Eq.~\eqref{state}. These cases have probabilities $\frac{1}{3}$ and $\frac{2}{3}$,
respectively. The rate credited is
\begin{equation}\label{split}
  R_8(v) = \frac{3v(1-v)^2}{8}
    \left(\frac{\log_2 3}{3} + \frac{2y}{3}\right).
\end{equation}

At fixed $0<v<1$ the laws of large numbers justify pooling the flagged outcomes. Take
the asymptotic repetition limit before taking $v$ to zero. Triple-rail encoding
transmits a qutrit on count one with rate $v\frac{\log_2 3}{3}$~\cite{r1}. The slopes of
Eqs.~\eqref{direct} and~\eqref{split} are $\frac{2y}{5}$ and
$\frac{\log_2 3}{8}+\frac{y}{4}$. Each beats the triple-rail slope precisely when
\begin{equation}\label{slopes}
  y > \frac{5 \log_2 3}{6} = 1.32080208\ldots, \quad
  \text{equivalently} \quad
  \frac{Y}{n} > c \coloneqq \frac{5 \ln 3}{6}.
\end{equation}
This is a statement about the leading coefficient. At fixed positive survival the
rank-ten term in Eq.~\eqref{direct} can already reverse the comparison for an early
strategy.

\section{Complete linear reports}\label{linear}

Identify the five sites at each position with $\mathbb{F}_5$ by an arbitrary fixed
bijection. The bijections may differ across positions. In this section $S=T=M X$ is the
entire syndrome of a matrix $M$ over $\mathbb{F}_5$. Adding a known constant vector to
this output does not affect the argument.

\begin{theorem}[Linear reports]
For every $n \geq 1$, every joint law $p$ of the occupied pairs, every such $M$ and every
separating reply as in Section~\ref{model},
\begin{equation}\label{rank}
  H(X \mid E,T,R) \leq n B - 0.18\,\operatorname{rank}(M) .
\end{equation}
The loss is measured in nats relative to the optimum in Eq.~\eqref{early}.
\end{theorem}

Theorem 1 also bounds the yield when Bob makes the full syndrome measurement and
communicates only a function of the result. Giving the full classical result to both
laboratories can only increase their options. If the syndrome is instead computed
coherently, used to evaluate a function and uncomputed before that function is measured,
the theorem need not apply.

\begin{proof}
Imposing the syndrome can reduce the number of possible survivors in a box. At the same
time the syndrome can bias each orientation and let Alice put the more probable endpoint
on the larger side. We control these effects in the same decomposition of $M$.
Section~\ref{interpolate} combines the bounds. The borderline density requires a
separate calculation on a cycle of length five.

\subsection{Density decomposition and disjoint bases}\label{layers}

Set aside the zero columns. Conditional on $A$, the orientation at each such column
remains fair even given $T$ and $R$. Its expected log side size is at most $B$. Read the
nonzero columns first in the entropy chain. Bound each remaining term by its expected
log side size. If all columns are zero the result follows.

Starting with the zero subspace, choose from the remaining columns a set maximizing
cardinality divided by rank modulo the current subspace, breaking ties by larger
cardinality. Enlarge the subspace by the span of the chosen set and repeat. All
remaining columns have nonzero image in the new quotient, since adding a column in that
span would have increased the ratio. Call the successive sets $I_j$, with cardinalities
$N_j$, rank increments $r_j$ and densities $d_j=\frac{N_j}{r_j}$. The ranks add to
$\operatorname{rank}(M)$. A rise in density would make the union of two successive sets
better than the first, so the densities are nonincreasing. In the quotient for layer
$j$,
\begin{equation}\label{uniform}
  \lvert U\rvert \leq d_j\,\operatorname{rank}(U) \quad (U \subseteq I_j).
\end{equation}

Use output coordinates adapted to the nested spans. Apply invertible row operations,
then discard the identically zero rows. Write $T_j$ for the $r_j$ coordinates added at
layer $j$ and $W_j$ for the survivor labels in strictly later layers. Let $W_0$ contain
all nonzero-column labels. Thus $T_j$ depends on the current layer and a shift fixed by
$W_j$, and all later outputs are fixed by $W_j$.

\textbf{Basis selection.} Fix one layer of rank $r$, size $N$ and density $d$. For any
integer $1 \leq k \leq d$ there is a distribution on unions of $k$ pairwise disjoint bases
under which each column is included with probability $\frac{k}{d}$. We give the argument
using the matroid partition theorem~\cite{r13}. For $k=1$ this is the uniform density
characterization of Devriendt and Mulas~\cite{r14}.

For a vector $z \in [0,1]^N$, write $z(U)=\sum_{i \in U} z_i$. Impose $z(I_j)=k r$ and
$z(U) \leq k\operatorname{rank}(U)$ for all $U$. The constant vector $\frac{k}{d}$ is
feasible by Eq.~\eqref{uniform}. Tight sets are closed under union and intersection by
rank submodularity. In a maximal chain of tight sets from the empty set to the whole
layer, each successive difference has integral mass. If it contains a fractional
coordinate, it contains two. No tight set separates them, since intersecting such a set
with the upper chain member and adjoining the lower member would refine the chain. A
sufficiently small transfer between the two coordinates in either direction is feasible.
Hence every vertex is integral. Decompose the constant vector into vertices. Each
selected set has size $k r$ and splits by Edmonds' criterion into $k$ independent sets,
necessarily bases.

\subsection{How the syndrome restricts the support}\label{support}

For a cut and a loss, let $m_i$ be the size of the side available to the survivor at
position $i$. Put $u=\cos(\frac{\pi}{5})$ and $v_0=\cos(\frac{2\pi}{5})$. For a uniform
label on a side of size $m$, the absolute values of its five Fourier coefficients, in
some order, are $1,u_m,u_m,v_m,v_m$, where
\begin{equation}
  \bigl((u_m,v_m)\bigr)_{m=1}^4 =
    \left((1,1), (u,v_0),
      \left(\frac{2u}{3},\frac{2v_0}{3}\right),
      \left(\frac{1}{4},\frac{1}{4}\right)\right).
\end{equation}
Indeed, the average of two fifth roots has modulus $u$ or $v_0$ at a nontrivial
frequency, and the sum on a complementary set is the negative of the original sum.
Define
\begin{equation}\label{chars}
  c_m(d) = -\ln \frac{1+2u_m^d+2v_m^d}{5}, \quad
  g_m(d) = \ln m - \frac{c_m(d)}{d}, \quad
  a_m(d) = d g_m(d).
\end{equation}

Condition on $E,T,R,W_j$. To count the assignments consistent with the current layer
output, draw a label uniformly and independently from each available side. This is a
counting device only. Write $f_i(\xi)$ for the modulus of the single-site character
average at the inner product of column $i$ with a uniform frequency
$\xi \in \mathbb{F}_5^r$. Fourier inversion and the triangle inequality bound the
probability of the required sum by $\mathbb{E}_\xi\prod_i f_i(\xi)$. Let $\pi_K$ be the
basis distribution above with $k=1$. The inclusion probabilities and Hölder's inequality
give
\begin{equation}\label{holder}
  \mathbb{E}_\xi \prod_i f_i(\xi)
    = \mathbb{E}_\xi \prod_K
      \left(\prod_{i \in K} f_i(\xi)^d\right)^{\pi_K}
    \leq \prod_K
      \left(\mathbb{E}_\xi \prod_{i \in K} f_i(\xi)^d\right)^{\pi_K}.
\end{equation}
Only bases of positive probability enter. On a basis the frequency evaluations are
independent uniform field elements, so the expectation for each factor is
$\exp(-c_{m_i}(d))$. Multiplying by the product of the side sizes gives a log count at
most $\sum_i g_{m_i}(d)$. This is an upper bound even if some counted assignments have
zero amplitude. Alternatively, specifying all the labels except those in one basis
determines the rest, giving the bound $(N-r)\ln 4$.

Write $Y_j=H(X_{I_j} \mid E,T,R,W_j)$. Read layers in reverse order and use the
zero-column estimate. The support bounds give
\begin{equation}\label{supportbound}
  Y \leq N_0 B + \sum_j Y_j, \quad
  Y_j \leq \min\left((N_j-r_j)\ln 4,\,
    \frac{1}{d_j} \sum_{i \in I_j} \mathbb{E}\,a_{m_i}(d_j)\right),
\end{equation}
where $N_0$ counts the zero columns.

\subsection{How much can an orientation be biased?}\label{orientation}

Order the two sites of each pair once and for all. Let $O_i$ be the fair bit selecting
the survivor given $A$. Define
\begin{equation}\label{deficits}
  L_j = \sum_{i \in I_j} I(O_i;T \mid A,W_j), \quad
  D_j = \sum_{\ell \leq j} r_\ell \ln 5 - H(T_{\leq j} \mid A,W_j), \quad
  D_0 = 0 .
\end{equation}
The $D_j$ are nonnegative. Each summand of $L_j$ is the mean binary divergence of the
orientation posterior from a fair coin. Further conditioning the posterior on $R$ does
not change it, since the reply uses only $A,T$.

For any integer $1 \leq k<d_j$ we claim
\begin{equation}\label{retained}
  \left(1-\frac{k}{d_j}\right)L_j \leq D_{j-1}-D_j+r_j\delta_k, \quad
  \delta_k =
    \begin{cases}
      \ln 5-\frac{3}{2}\ln 2 & k=2 \\
      \ln(1+2u^{2k}+2v_0^{2k}) & k\neq 2
    \end{cases}.
\end{equation}
Draw a set $K$ independently of the experiment from the distribution on \emph{unions of
disjoint bases} in Section~\ref{layers}. The $k$ bases within a draw need not be
independent. Fix $K$ and put $U=I_j \setminus K$. Conditional independence of the
orientation bits before observing $T$ gives
\begin{equation}
  \sum_{i \in U} I(O_i;T \mid A,W_j) \leq I(O_U;T \mid A,W_j).
\end{equation}
Later outputs are fixed. In the conditional entropy subtracted on the right, read $T_j$
first and then reveal $O_K$ as well as $O_U$ when bounding the remaining entropy below.
Since $W_{j-1}$ now specifies the whole current layer together with $W_j$, we have
\begin{equation}
  H(T_{\leq j} \mid A,W_j,O_U) \geq H(T_j \mid A,W_j,O_U)
    + H(T_{<j} \mid A,W_{j-1}).
\end{equation}
It therefore suffices to prove
\begin{equation}\label{retainedentropy}
  H(T_j \mid A,W_j,O_U) \geq r_j(\ln 5-\delta_k) .
\end{equation}
Averaging the resulting inequality over $K$ proves Eq.~\eqref{retained}, since each site
belongs to $U$ with probability $1-\frac{k}{d_j}$.

Given $A,W_j,O_U$, the sum on $K$ is a translate of a sum of independent fair bits times
the retained columns, each scaled by a nonzero endpoint difference. Parseval's identity
expresses its collision probability as the mean squared modulus of its Fourier
transform. Apply Eq.~\eqref{holder} to squared two-site factors using a uniform choice
among the $k$ disjoint retained bases. The collision probability is at most
$\left(\frac{1+2u^{2k}+2v_0^{2k}}{5}\right)^{r_j}$. By Jensen's inequality the Shannon
entropy is at least the negative log collision probability.

\textbf{Two bases.} We need a sharper bound when $k=2$. Use the second scaled basis as
coordinates. The sum is then $Z+V$ up to translation, where $H(Z)=r_j\ln 2$ from the
first basis and $V$ consists of independent fair bits independent of $Z$. In one
coordinate let $p_i$ be the cyclic law of the input $Z$, and put $w_i=p_i+p_{i-1}$, with
indices modulo five. Direct expansion gives
\begin{equation}
  2H(Z+V)-2\ln 2-H(Z)
    = \sum_{i:p_i>0} p_i \ln \frac{p_i}{w_i w_{i+1}} \geq 0 .
\end{equation}
The last step is log-sum, since $\sum_i w_i w_{i+1}=1-\sum_i p_i p_{i+2} \leq 1$. In the
chain rule for the vector sum, condition on both input prefixes $Z_{<i},V_{<i}$ instead
of just their sum, which can only lower the conditional entropy. Apply the scalar
estimate conditionally and sum. The result is at least $r_j\ln 2+\frac{H(Z)}{2}$,
proving Eq.~\eqref{retainedentropy} for $k=2$. For related entropy inequalities on
cyclic groups see Refs.~\cite{r15,r16}.

\subsection{Combining the estimates}\label{interpolate}

For each density select a coefficient $C$ and an integer $k$ as in
Table~\ref{coefficients}. Make a consistent choice for all layers at a common endpoint.
The resulting coefficients $C_j$ are nonincreasing in layer order.

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cccccc@{}}
\toprule
Density $d$ & $[1,2]$ & $[2,d_\ast]$ & $[d_\ast,6]$ & $[6,12]$ & $[12,\infty)$ \\
\midrule
$k$ & pivots & $1$ & $2$ & $3$ & $\lfloor d/2\rfloor$ \\
$C$ & $0$ & $0.63$ & $1.01$ & $2$ & $d/4$ \\
\bottomrule
\end{tabular*}
\small
\caption{%
  Coefficients for the layer bound. The junction is $d_\ast=\frac{51}{14}$. The first
  interval uses the support determined by a basis.}
\label{coefficients}
\end{table}

For $1 \leq d \leq 2$, the pivot bound in Eq.~\eqref{supportbound} suffices per rank
because $d B-(d-1)\ln 4 \geq 2B-\ln 4>0.18$. Otherwise set $t=C(d-k)>0$. At site $i$ let
$p_i$ be the probability of the first endpoint given $A,W_j,T$, and let $m$ be the size
of the side containing that endpoint in the actual reply. The opposite endpoint lies on
the other side. Define
\begin{equation}\label{charge}
  Q(d,p_i,m) = p_i a_m(d) + (1-p_i)a_{5-m}(d)
    - t\,D\left(p_i \parallel \frac{1}{2}\right),
\end{equation}
where $D(p_i\parallel\frac{1}{2})$ is binary relative entropy. Write $\overline{Q}_j$
for the mean of this quantity over sites in $I_j$ and the joint law of $A,W_j,T,R$. From
Eqs.~\eqref{supportbound} and~\eqref{retained},
\begin{equation}\label{paymentrank}
  Y_j \leq r_j \overline{Q}_j + \frac{t L_j}{d_j}
    \leq r_j \bigl(\overline{Q}_j+C_j\delta_k\bigr) + C_j(D_{j-1}-D_j).
\end{equation}
It remains to bound the \emph{actual mean}
\begin{equation}\label{goalrank}
  \overline{Q}_j + C_j\delta_k \leq d_j B - 0.18 .
\end{equation}

Without any constraint on $p$, the binary Gibbs inequality gives
\begin{equation}\label{gibbs}
  Q(d,p,m) \leq F_m(d) \coloneqq
    t \ln \frac{\exp\left(\frac{a_m(d)}{t}\right)
              + \exp\left(\frac{a_{5-m}(d)}{t}\right)}{2} .
\end{equation}
For fixed $p,m,k,C$ the left side is convex in $d$ because each $a_m$ is a log sum of
exponentials of affine functions. Thus, on each finite interval in
Table~\ref{coefficients}, it suffices to check the endpoints while holding the
distribution of posteriors and cuts fixed. Interpolation concerns the formula in
Eq.~\eqref{charge}. It does not require realizing that distribution by matrices of
different densities.

At 2, 6 and 12, with the adjacent finite-interval choices of $k,C$, Eq.~\eqref{gibbs}
suffices. The calculation in
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/density.py}{\code{density.py}}
checks
\begin{equation}
  \exp(0.18)\,(\exp \delta_k)^C
    \left(\frac{\exp\left(\frac{a_m}{t}\right)
               +\exp\left(\frac{a_{5-m}}{t}\right)}{2}\right)^t
    < 6^{\frac{d}{2}}
\end{equation}
for $m=1,2$, the other two sizes following by symmetry. The powers have rational
exponents. They are bounded by integer power comparisons on a $2^{-44}$ grid, using the
masses below, and $\exp(0.18)$ by the Taylor sum through degree 20 plus twice its next
term. At $d_\ast$ the unrestricted Gibbs margins for $m=1$ are only about $0.17874$ and
$0.17861$. To prove Eq.~\eqref{goalrank} there we use an additional constraint on the
law of $p_i$.

\subsection{The five-cycle at the junction}\label{junction}

Set $d=d_\ast$ and suppress it in the arguments of $a_m$. Fix $A,W_j$ at an active site.
The \emph{full} syndrome is the sum of a noise vector from the other orientations and
one of two distinct translates, with equal probabilities. The noise is independent of
the site's bit. Absorb the first translate into the noise. The coset modulo the line
generated by the difference of the translates gives no information about this bit.
Conditional on such a coset of positive probability, choose coordinates on the line so
the difference is one. Write $q_l$ for the conditional noise law on $\mathbb{F}_5$ and
$w_l=q_l+q_{l-1}$. Output $l$ has probability $\frac{w_l}{2}$ and first-endpoint
posterior $\frac{q_l}{w_l}$ if $w_l>0$.

For each possible output list the side size $m_l \in \{1,2,3,4\}$ assigned to the first
endpoint. A randomized response gives an average of such lists, since it cannot
condition further on the orientation. Write
\begin{equation}
  b_l = \exp \frac{a_{m_l}+a_{5-m_{l+1}}}{2t}.
\end{equation}
Reindexing the two appearances of each $q_l$ in the mean of Eq.~\eqref{charge} gives
\begin{equation}\label{cycle}
  \begin{aligned}
    \sum_{l:w_l>0} \frac{w_l}{2}
      Q\left(d_\ast,\frac{q_l}{w_l},m_l\right)
      &= t \sum_{l:q_l>0} q_l \ln \frac{b_l\sqrt{w_l w_{l+1}}}{2q_l} \\
      &\leq t \ln \left(\frac{1}{2}\sum_l b_l\sqrt{w_l w_{l+1}}\right)
       \leq t \ln \frac{\lambda_{\mathrm{max}}(D)}{2}.
  \end{aligned}
\end{equation}
Here $D$ is the symmetric adjacency matrix of a five-cycle with weights $b_l$ on edges
$(l,l+1)$. The first inequality uses Jensen's inequality, adding the remaining
nonnegative terms when some $q_l=0$. The second uses the Rayleigh quotient at the vector
with entries $\sqrt{w_l}$, of squared norm two. Zero-probability outputs require no
posterior. This bound is exact for the line relaxation. For a positive top eigenvector
$z$ of squared norm two, set $q_l=\frac{b_l z_l z_{l+1}}{\lambda_{\mathrm{max}}}$. These
entries sum to one, and the eigenvector equation gives $w_l=z_l^2$, attaining both
inequalities. Attainment on different lines simultaneously is unnecessary.

\textbf{Finite verification.} At any of the endpoints put
\begin{equation}
  U = 2\left[\left(\frac{\sqrt{5}+1}{2}\right)^d
           + \left(\frac{\sqrt{5}-1}{2}\right)^d\right].
\end{equation}
Equation~\eqref{chars} gives, in order of increasing $m$,
\begin{equation}
  \bigl(\exp(a_m)\bigr)_{m=1}^4
    = \left(1,\frac{2^d+U}{5},\frac{3^d+U}{5},\frac{4^d+4}{5}\right).
\end{equation}
The following integers bound $10^5\exp(\frac{a_m}{2t})$ from above at $d_\ast$, and
$\ell$ bounds the largest eigenvalue in Eq.~\eqref{cycle}.
\begin{table}[H]
\centering
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$k$ & $C$ & $m=1$ & $m=2$ & $m=3$ & $m=4$ & $\ell$ & Margin \\
\midrule
1 & 0.63 & 100000 & 160930 & 217620 & 283160 & 9.005 & 0.181085 \\
2 & 1.01 & 100000 & 161195 & 218205 & 284175 & 9.063 & 0.180878 \\
\bottomrule
\end{tabular}
\small
\caption{%
  Bounds for the two uses of the five-cycle. The last column rounds
  $d_\ast B-t\ln(\frac{\ell}{2})-C\delta_k$ down to millionths of a nat per rank.}
\label{linebounds}
\end{table}

The program
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/line_price.py}{\code{line\_price.py}}
checks the four integers by rational powers using $\sqrt{5}<2.236068$. In every one of
$4^5$ lists at each coefficient, replace the two exponential factors of each $b_l$ by
the corresponding upper bounds. Increasing positive edge weights cannot decrease the top
eigenvalue, since one may take a nonnegative maximizing vector. For the rounded matrix
$D'$ all five leading principal minors of $\ell I-D'$ are positive. Multiplication by
$10^{10}$ makes the matrix integral. The final determinant includes the wraparound edge
and both directed cycles. Thus $\lambda_{\mathrm{max}}(D)<\ell$. The logarithm bounds
use the odd series for $2\operatorname{atanh}(\frac{x-1}{x+1})$ through degree 199 with
a geometric remainder. Both margins exceed $0.18$. This bounds the actual conditional
mean and proves Eq.~\eqref{goalrank} on the finite intervals.

\subsection{The unbounded interval and summation}

For $d \geq 12$, $C=\frac{d}{4}$ and $k=\left\lfloor\frac{d}{2}\right\rfloor$, so
$\frac{t}{d}\geq\frac{d}{8}$. Since $u^2<0.655$ and $v_0^2<0.096$,
\begin{equation}
  C\delta_k \leq (k+1)(0.655^k+0.096^k) < 0.74 .
\end{equation}
The bound decreases from $k=6$. For $m \geq 2$, $c_m$ is increasing and exceeds $1.38$ at
12. The mass formulas give $0\leq g_3-g_2\leq\ln(\frac{3}{2})$ and
$0 \leq g_4-g_1 \leq \ln 4$. Write $F_m$ in Eq.~\eqref{gibbs} as the mean of $a_m$ and
$a_{5-m}$ plus $t\ln\cosh(\frac{a_m-a_{5-m}}{2t})$. From $\ln\cosh x\leq\frac{x^2}{2}$,
the excess over $d B$, including $C\delta_k$, is at most
\begin{equation}
  \begin{cases}
    -1.38+\left(\ln\left(\frac{3}{2}\right)\right)^2+0.74
      & m \in \{2,3\}\\
    -12(B-\ln 2)-0.69+(\ln 4)^2+0.74
      & m \in \{1,4\}.
  \end{cases}
\end{equation}
Both are below $-0.18$, as checked in
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/density.py}{\code{density.py}}.
This finishes Eq.~\eqref{goalrank}.

Finally, for $J$ layers, the residual sum in Eq.~\eqref{paymentrank} is
\begin{equation}
  \sum_{j=1}^J C_j(D_{j-1}-D_j)
    = \sum_{j=1}^{J-1} (C_{j+1}-C_j)D_j-C_J D_J \leq 0 .
\end{equation}
Adding the zero-column bound gives Eq.~\eqref{rank}.
\end{proof}

\section{What one bit can change}\label{construction}

For any actual transcript $(e,s,r)$, write $\mathcal{B}$ for the survivor box and
$Q_{\mathcal{B}}$ for the uniform law on it. From Proposition 1,
\begin{equation}\label{ledger}
  Y-n B = \bigl(\mathbb{E}\ln \lvert\mathcal{B}\rvert-n B\bigr)
    - \mathbb{E}\,D\bigl(P_{X \mid E,S,R}\parallel Q_{\mathcal{B}}\bigr).
\end{equation}
The first term rewards moving survivors to larger sides. The second charges for the
nonuniformity created inside the boxes, including zeros. Improving the first term alone
can give the wrong answer.

\subsection{A weak measurement on three blocks}\label{weak}

Here is a small instance where both terms can be evaluated directly. Mark sites 0 and 1
by opposite signs, setting $f=(1,-1,0,0,0)$. On three positions put
\begin{equation}\label{marks}
  U(x) = \prod_{i=1}^3 f(x_i), \quad
  V(a) = \prod_{i=1}^3 \sum_{j \in a_i} f(j).
\end{equation}
Bob reports $s \in \{+1,-1\}$ with likelihood $\frac{1+s t\,U(x)}{2}$ for
$t=\frac{91}{2\,000\,000}$. Both outcomes have positive probability at every word. A
second component will cancel an imbalance in the first. Its small adjustment tunes the
gain.

\textbf{Two tables.} Use the same small side at every position, $\{3,4\}$ for $i=0$ and
$\{0,4\}$ for $i=1$. Each table has $6^3=216$ crossing pair words. The respective
probabilities on those words are
\begin{equation}
  P_0(a) = \frac{1+\left(\frac{121}{320}\right)t\,V(a)}{216}, \quad
  P_1(a) = \frac{1-t\,G(a)}{216}.
\end{equation}
For a crossing pair in the second table let $j$ be its small-side site and $l$ its other
site. Put $b_0=\frac{1}{12}$, $b_2=f(j)-\frac{1}{2}$, $b_3=f(l)+\frac{1}{3}$ on this
pair, and set
\begin{equation}
  G(a) = \sum_{d \in \{0,2,3\}^3 \setminus \{\mathbf{0}\}}
    \frac{\left(\frac{4054651}{10^7}\right)\sum_i d_i-1}
         {2^{\lvert\{i:d_i \neq 0\}\rvert}-1}
    \prod_i b_{d_i}(a_i).
\end{equation}
The constants specify rational probabilities. Under the uniform crossing law the
positions are independent. In each nonconstant product a factor has mean zero. Both
tables are positive on their stated supports and zero elsewhere. Direct summation gives
\begin{equation}
  m = \mathbb{E}_{P_0} V(A) = \frac{11011}{2160000000}, \quad
  z = \mathbb{E}_{P_1} V(A) = \frac{1727434927659661}{373248000000000000}.
\end{equation}

\textbf{One preparation for both answers.} Set $w_0=\frac{z}{m+z}$ and $w_1=1-w_0$.
Independently at each site position, permute the two marked sites among themselves and
the three neutral sites among themselves. For such a tuple $g$ let $\chi(g)$ be the
product of its three marked permutation signs. For fixed $s$ give a reply $(i,g)$ and a
pair word $a$ the pre-measurement mass
\begin{equation}\label{smallmass}
  M_s(a,i,g) = \frac{w_i}{864}\,P_i(g^{-1}a)\,\mathbf{1}_{\chi(g)=(-1)^i s}.
\end{equation}
Each sign has $\frac{12^3}{2}=864$ tuples. Crucially $p(a)=\sum_{i,g} M_s(a,i,g)$ is the
same for both signs. To see this, classify each pair by its number of marks. If a pair
has zero or two, the marked swap preserves that pair while changing the sign of $g$.
Otherwise the only further distinction after averaging is the product $V(a)= \pm 1$.
Summed over both tables, the imbalance is $s(w_0 m-w_1 z)=0$. Every word has positive
mass, since the second table reaches every mark count and both product signs. The two
individual tables have different supports.

Alice prepares $p$ by Eq.~\eqref{prep}. After receiving $s$ she uses the kernel
$\frac{M_s(a,i,g)}{p(a)}$ and announces $(i,g)$, specifying the relabeled cuts of table
$i$. The entries sum to one at each $a,s$. Bob's likelihood appears once in
Eq.~\eqref{weights} and does not enter this normalization.

\textbf{Evaluation.} Undo $g$ in the sum for each row. The statistic $U$ acquires the
sign $\chi(g)$, so the two values of $s$ and their 864 copies cancel the denominators 2
and 864. For cells with $a_j=\{x_j,e_j\}$ and $x_j \neq e_j$ put
\begin{equation}
  c_i(x,e) = \frac{w_i P_i(a)}{8}\bigl(1+(-1)^i t\,U(x)\bigr), \quad
  D_i(e) = \sum_x c_i(x,e).
\end{equation}
The two tables together have mass one. Summing $c_i(x,e)\ln\frac{D_i(e)}{c_i(x,e)}$ over
positive cells gives $Y$. The two terms in Eq.~\eqref{ledger} are about $1.05712935$ and
$1.05679796$ in units of $10^{-10}$ nats. Subtracting with directed bounds gives
\begin{equation}\label{weakmargin}
  4.78098 \cdot 10^{-14} < \frac{Y-3 B}{\ln 2} < 4.78099 \cdot 10^{-14}
\end{equation}
in ebits per triple. The two checks
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/gain.py}{\code{gain.py}}
and
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/second_gain.py}{\code{second\_gain.py}}
group logarithms of integers and sum logarithms of row ratios, respectively. Both reduce
the arguments to $[1,2]$ and bound the odd series as in Eq.~\eqref{oddlog}, with 60 and
48 terms respectively. To test the mechanism, replace Bob's coin by a fair one, or
reverse its bias, keeping the replies fixed. Both changes give a loss against $3B$.

\subsection{A deterministic projection}\label{deterministic}

The previous test used a weak bias. To gain with a projection, we correlate many triples
by a common sign. Bob tests for a large fluctuation without measuring its direction.

\begin{theorem}[Strict gain over early choice]
For $n=93\,600\,000\,000$ there exist a joint pair law, a deterministic two-outcome
projection by Bob and a stochastic separating reply by Alice such that
\begin{equation}\label{gain}
  Y-n B > 1.08 \cdot 10^{-13} \text{ nats}.
\end{equation}
On the same preparation Alice can attain $n B$ if Bob omits the projection.
\end{theorem}

\begin{proof}
We specify joint reference laws of cuts, pairs and orientations. One marginal determines
Alice's preparation. Two different conditional laws determine her replies to the
outcomes of Bob's projection. No party measures which component of a mixture is used.

\subsubsection{Correlated preparations on triples}\label{triples}

Group the flags into triples. Give the five labels the marks $f=(1,-1,0,0,0)$ and call
the last three labels neutral. Again we use cuts of sizes two and three. Identify each
cut with its smaller side. Define three reference laws on a triple.

\begin{itemize}
  \item Under $C_0$ each of the three small sides is an independent uniform pair of
  neutral sites.
  \item Under $C_\sigma$, for $\sigma \in \{+1,-1\}$, each small side contains one
  marked and one neutral site. Draw the three cuts uniformly subject to the product of
  the three small-side marks being $\sigma$.
\end{itemize}

Call the first type neutral and the second split. Conditional on the cuts, in each case
choose a uniform crossing pair among the six possibilities at each position,
independently, and then choose independent fair orientations. Use the statistics $U,V$
from Eq.~\eqref{marks}, now with
\begin{equation}
  t = \frac{1}{12000}, \quad w = \frac{64}{12037}.
\end{equation}
Define
\begin{equation}\label{laws}
  B_0 = (1-w) C_0 + \frac{w}{2}(C_+ + C_-), \quad
  B_\pm = (1-w) C_0 + w C_\pm .
\end{equation}
On the pair words alone, the density of $B_\pm$ relative to $B_0$ is $1 \pm t V$. To see
this, suppose each occupied pair has one marked and one neutral endpoint. Of its three
compatible split cuts, two put that mark on the small side and one puts the other mark
there. Under the neutral law the fraction of compatible cuts at each position is
$\frac{2}{3}$, and under the uniform mixture of split laws it is $\frac{1}{2}$. The
fraction of the conditional baseline mass from the split component is therefore
\begin{equation}
  \frac{\frac{w}{8}}{(1-w)\left(\frac{2}{3}\right)^3+\frac{w}{8}}
    = 27 t .
\end{equation}
On this component the mean of the small-side sign product given the pairs is
$\frac{V}{27}$. This proves the density identity. If $V=0$, a mark swap at a position
containing both or neither mark preserves the pair and cancels the preference. Every
pair admits a split cut, so all pair words have positive mass. The density identity
still holds on adjoining fair orientations. It generally fails on adjoining the cuts.

For a group of $m=2\,400\,000\,000$ triples use the joint law
\begin{equation}\label{groupmix}
  P = \frac{1}{2}\bigl(B_+^{\otimes m}+B_-^{\otimes m}\bigr), \quad
  P_0 = B_0^{\otimes m}.
\end{equation}
Its pair marginal has density
\begin{equation}\label{mixture}
  F = \frac{F_+ + F_-}{2}, \quad
  F_\pm = \prod_{i=1}^m (1 \pm t V_i)
\end{equation}
with respect to that of $P_0$. The same latent sign governs all triples in a group. If
it were resampled independently for each triple, their joint law would simply be $P_0$.
Use thirteen independent groups. The preparation in Eq.~\eqref{prep} uses the product of
their $P$ pair marginals, so $n=39m$.

\subsubsection{The measurement and the two replies}\label{measurement}

Within each group compute the sum $s=\sum_{i=1}^m U_i$ and the integer score
$j=\left\lfloor\frac{\lvert s\rvert+250}{500}\right\rfloor$. Let $\mathcal{C}$ be the
set of score vectors $(j_1,\ldots,j_{13})$ for which every entry is at most 180 and
their sum is at least 676. Bob's binary projection tests membership in $\mathcal{C}$.
Neither the thirteen scores nor their component sums are measured individually.

On \emph{yes}, Alice uses the conditional law of the cuts given her pairs in $P_0$
independently in each group. On \emph{no}, she uses that conditional law in $P$. These
kernels are defined on all inputs and are implemented by a single square root for each
announced cut tuple. In particular, they do not require different preparations.

If Bob stays silent, Alice can use the no kernel unconditionally. At any supported cut
tuple, every crossing pair word is then equally probable under the joint law.
Conditional on the losses, the survivor is uniform on its box. Fair orientations give
the mean log box size $n B$, so this achieves the global early optimum on the chosen
input.

\subsubsection{Accounting for the complementary outcome}\label{account}

Use $\mathbb{E}_0$ for expectation under $P_0$ and $\mathbb{E}_+$ for expectation under
$B_+^{\otimes m}$. In one group let $L$ be the log box size and $\mathcal{A}_j$ the
event of score $j$. Swapping the two marks on the first position of every triple
interchanges the signs and negates $s$, preserving the score and box size. Hence
\begin{equation}
  p_j = \mathbb{E}_+ \mathbf{1}_{\mathcal{A}_j}
      = \mathbb{E}_0 \bigl[F\,\mathbf{1}_{\mathcal{A}_j}\bigr].
\end{equation}
Let $\varphi$ be any function of the cuts and losses invariant under this swap, and
$N=\mathbb{E}_0\exp(\varphi)$. Put
\begin{equation}\label{single}
  W_j = \mathbb{E}_0 \bigl[\mathbf{1}_{\mathcal{A}_j} F
    (L-\ln F+\varphi-\ln N)\bigr]
    - \mathbb{E}_+ \bigl[\mathbf{1}_{\mathcal{A}_j} L\bigr].
\end{equation}
With $p_{\mathrm{y}}$ denoting the probability of yes, we claim
\begin{equation}\label{payment}
  \begin{aligned}
    p_{\mathrm{y}} &= \sum_{\boldsymbol{j}\in\mathcal{C}}
      \prod_{i=1}^{13} p_{j_i}, \\
    Y-n B &\geq 13 \sum_{\boldsymbol{j}\in\mathcal{C}} W_{j_1}
      \prod_{i=2}^{13} p_{j_i}-h(p_{\mathrm{y}}).
  \end{aligned}
\end{equation}

To prove the second line, write $Z=(E,S,R)$ for the row label and $P^\star$ for the
actual law on survivor and row. For any reference distribution $Q$ on rows that covers
the actual support,
\begin{equation}\label{rowidentity}
  H(X \mid Z) =
    \mathbb{E}_{P^\star} \ln \frac{Q(Z)}{P^\star(X,Z)}
      + D(P_Z^\star \parallel Q).
\end{equation}
The reference need not be a possible measurement. Give \emph{yes} mass $p_{\mathrm{y}}$
with independent group rows drawn from $P_0$ and tilted by $\frac{\exp(\varphi)}{N}$,
and give \emph{no} the remaining mass with independent group rows drawn from $P$.

On \emph{yes} the actual cell weight divided by the corresponding untilted $P_0$ product
weight is $\prod_i F_i$. The row-to-cell ratio under the untilted law is the box size.
Thus on yes the logarithm in Eq.~\eqref{rowidentity} is
\begin{equation}
  \ln p_{\mathrm{y}} + \sum_{i=1}^{13} (L_i-\ln F_i+\varphi_i-\ln N).
\end{equation}
On \emph{no} the actual cell weight equals the omission weight on the retained cells.
The logarithm is then $\ln(1-p_{\mathrm{y}})+\sum_i L_i$. Subtracting the full omission
mean $n B$ cancels the contribution on no. The remaining subtraction is the omission log
size on the yes event. Group independence before selection, sign symmetry and the
nonnegative divergence in Eq.~\eqref{rowidentity} now give Eq.~\eqref{payment},
including the entire binary entropy. The groups need not be independent conditional on
yes.

\subsubsection{Finite evaluation}\label{gaincheck}

On histories typical of one sign, averaging the two densities in Eq.~\eqref{mixture} can
nearly halve the larger one. This is an \emph{average} saving. For instance, if every
occupied pair is $\{0,1\}$, all $V_i$ vanish and $F_+=F_-=F=1$. Orientations with
$s=26\,000$ in each group give thirteen scores of 52 and pass the test, yet on these
histories there is no saving from the sign mixture. Appendix A bounds the residual
overlap instead of crediting $\ln 2$ on every hit.

The reference tilt used there depends on the losses only in the proof. Four powers of
three-term Laurent polynomials and a finite convolution over group scores give
\begin{equation}\label{numerical}
  1.01310939 \cdot 10^{-12} < p_{\mathrm{y}} < 1.01310940 \cdot 10^{-12}, \quad
  Y-n B \geq 10818141 \cdot 10^{-20} \text{ nats}.
\end{equation}
The directed bounds in Eq.~\eqref{numerical} imply Eq.~\eqref{gain}.
\end{proof}

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lrrr@{}}
\toprule
Score $j$ & Unconditional & Given yes & Score term (nats) \\
\midrule
0--19 & 56.385\% & 3.899\% & $-1.335$ \\
20--39 & 33.870\% & 20.019\% & $-0.998$ \\
40--59 & 8.842\% & 40.284\% & $10.107$ \\
60--79 & 0.872\% & 28.462\% & $14.986$ \\
80--99 & 0.030\% & 6.788\% & $5.381$ \\
100--180 & below 0.001\% & 0.547\% & $0.583$ \\
\bottomrule
\end{tabular}
\small
\caption{%
  One group's score distribution. For the last column replace $W_j$ in
  Eq.~\eqref{payment} by its lower estimate from Eq.~\eqref{groupbound}. Group by $j_1$,
  include the factor thirteen and divide by the lower estimate of $p_{\mathrm{y}}$.
  These are rounded diagnostics from the lower grid values. Scores above 180 imply no
  and are omitted.}
\label{diagnostics}
\end{table}

The estimated score in the certificate totals about 28.725 nats per yes before the
binary entropy cost of just under 28.618. A surplus of about 0.107 nats per yes is
weighted by a probability near $10^{-12}$. The certificate resolves a lower margin of
order $10^{-13}$ nats on a baseline above $8 \cdot 10^{10}$ nats. It does not estimate
the exact gain to that precision.

\subsection{A finite separation on collected flags}\label{finite}

There is a direct finite comparison between this bit and all early choices. Within a row
of positive mass, the Schmidt rank counts the words in the opposite box satisfying the
reported decision. On no, each group's cuts must be compatible with a single common sign
in Eq.~\eqref{groupmix}. Specifically, every triple must be neutral or split, and all
split triples in that group must have the same small-side mark product. A group with no
split triple admits either sign. If the condition fails the entire no row is absent. On
the remaining no rows the words have equal weights. On yes the weights are proportional
to the product of the thirteen pair densities $F$. The log rank need not equal their
entropy.

In either case the rank is at most $3^n$. On one row the ratio of any two positive
weights is at most $\left(\frac{1+t}{1-t}\right)^{\frac{n}{3}}$. Since
$27(1+t)<64(1-t)$, every positive conditional Schmidt probability exceeds $2^{-2n}$. In
addition to the count records and the subsequent concentration procedure, Alice's
initial permutation outcome takes at most $\lceil n\log_2 120\rceil$ bits. Bob sends one
bit. The cuts, sides and recovered losses use at most $\lceil n\log_2 10\rceil$, $n$ and
$\lceil n\log_2 5\rceil$ bits, respectively. No shared randomness, preshared
entanglement or loss oracle is needed.

Take $k=10^{52}$ independent collections, each of size $n$ as in Theorem 2. Target
\begin{equation}\label{target}
  L_\ast = \left\lfloor\frac{k(n B+5 \cdot 10^{-14})}{\ln 2}\right\rfloor
    \quad \text{Bell pairs}.
\end{equation}
For the proof, sample a Schmidt index given each public row. Its surprisal in bits lies
in $[0,2n]$ with mean $\frac{Y}{\ln 2}$. By Eq.~\eqref{numerical} the sum of $k$ such
independent variables has mean more than $8 \cdot 10^{-14} k$ above $L_\ast+1$. The
expected conditional mass of entries greater than $2^{-L_\ast-1}$ is therefore at most
\begin{equation}\label{concentration}
  \exp\left(-\frac{2k(8 \cdot 10^{-14})^2}{(2n)^2}\right) < \exp(-1000)
\end{equation}
by Hoeffding's inequality~\cite{r17}. This is a bound on the mass averaged over the
public row sequence.

If the conditional mass exceeds one half, abort. Otherwise project away the large
entries, aborting on the discarded outcome. In both cases the conditional failure
probability is at most twice the excluded mass. On success each renormalized entry is at
most $2^{-L_\ast}$, so majorization gives exact conversion to the target~\cite{r18}. A
fixed product output on failure gives full trace-norm error at most $4\exp(-1000)$.

For the same target on $k n$ collected flags, any early scheme, even with another joint
preparation, has overlap $f$ satisfying $f L_\ast\ln 2 \leq k n B+\ln 2$ by
Eqs.~\eqref{fidelity} and~\eqref{early}. Hence $1-f>5 \cdot 10^{-25}$, using $B<1$,
$L_\ast\ln 2>k(n B+5 \cdot 10^{-14})-\ln 2$ and $n=93\,600\,000\,000$. This comparison
is conditional on having the required flags.

To account for collection from $N$ independent parent blocks, reserve each needed
category at a frequency below its true probability by $\delta>0$. By the same tail
inequality each shortage probability is at most $\exp(-2N\delta^2)$. Add twice this
probability per required category to the trace-norm error, discarding incomplete
collections. At fixed interior $v$ and fixed $n$, first increase the repetitions, then
let rate and frequency slacks tend to zero, and only then compare high-loss slopes.

\section{Why a binary report falls short of three rails}\label{limit}

The gain in Theorem 2 is measured against the best early choice. Improving the leading
channel rates in Section~\ref{rates} requires crossing a second, higher threshold.

\begin{theorem}[Binary reports]
In the experiment of Section~\ref{model}, let $S$ have at most two values. For every
positive integer $n$, every joint pair law $p$, every stochastic kernel from $X$ to $S$
and every joint separating reply,
\begin{equation}\label{bound}
  Y = H(X \mid E,S,R)
    < n \left(\ln\left(\frac{5}{2}\right)-\frac{1}{1250}\right) .
\end{equation}
\end{theorem}

In ebits per flag this gives $y<1.32077394$, while a tie requires $y=1.32080208\ldots$.
The two slopes in Section~\ref{rates} are then below $0.52830958$ and $0.52831380$,
respectively. Triple rail gives $\frac{\log_2 3}{3}>0.52832083$. The gap survives
averaging over publicly chosen preparations and lengths, weighting by the number of
flags actually used. The result permits one bit per collection, with a new bit on each
independent repetition. It does not bound arbitrary first measurements that mix the
survivor basis, nonseparating replies or further rounds before the terminal
distillation.

\begin{proof}
Write $D=(\frac{5}{2})^n$, $d=2^n$ and $\Delta=\ln D-Y$ throughout this proof. We use an
entropy bound based on box sizes for $n=1,2$ and $n \geq 26$. For $3 \leq n \leq 25$ we
impose simultaneous constraints on the two answers. The key is that $b_0(x)+b_1(x)=1$ on
every $x$.

\subsection{A law before the report}\label{hypothetical}

For a fixed possible report $s$, apply Alice's reply kernel to the original pair law
\emph{before} weighting the orientations by Bob's likelihood. The resulting hypothetical
reply law is
\begin{equation}
  \mu_s(r) = \sum_a p(a) q_s(r \mid a).
\end{equation}
It has total mass one for every $s$, even for an unused answer. Fix $s,r$ with
$\mu_s(r)>0$. Each word of survivor sides has probability $\frac{1}{d}$ under this
experiment, since every occupied pair crosses its cut and the orientations are
independently fair. Given any such side word, the pair law remains
\begin{equation}\label{prelaw}
  \pi_{s,r}(a) = \frac{p(a)q_s(r \mid a)}{\mu_s(r)}.
\end{equation}
The side word picks out one endpoint of each pair. Thus the pre-report distribution of
an individual survivor, conditional on all the sides, depends only on its own side. This
fact will be needed for the exceptional short cases.

The side word defines a box of volume $V$. Let $h_x$ denote the conditional probability
of $X=x$ there under the hypothetical experiment. Define
\begin{equation}\label{cell}
  t = \sum_x h_x b_s(x), \quad
  u_x = \frac{h_x b_s(x)}{t}, \quad
  K(u) = \left(\sum_x \sqrt{u_x}\right)^2 .
\end{equation}
Under the actual law the cell has probability $\mu_s(r)\frac{t}{d}$, and $u$ is the
posterior for $t>0$. A zero cell contributes nothing and needs no posterior. The loss
and the reply determine the word of sides. Retaining that word but dropping the rest of
the loss gives $Y \leq \mathbb{E} H(u)$ with these actual probabilities. Cauchy--Schwarz
gives
\begin{equation}\label{boxbudget}
  t K(u) \leq \sum_{x \text{ in box}} b_s(x), \quad
  \mathbb{E}\,K(u) \leq D .
\end{equation}
For the second inequality sum over the partition into boxes at each $s,r$, average with
$\mu_s$ for each $s$, then use the column sums of $b$ and $\frac{5^n}{d}=D$. This
argument permits any finite report alphabet.

\subsection{The support bound at short and long lengths}\label{lengths}

For any $\lambda \geq 0$,
\begin{equation}\label{envelope}
  H(u)-\lambda K(u) \leq \max_{1\leq k\leq V,\, k\text{ integer}} (\ln k-\lambda k).
\end{equation}
Indeed, fix all entries except two of total mass $a>0$ and write
$z=\frac{2\sqrt{u_i u_j}}{a}$ and $v=\sqrt{1-z^2}$. The varying part of the entropy has
second derivative $\frac{a(\operatorname{atanh}(v)-v)}{v^3}>0$ in $z$ on the interior.
If $L$ is the sum of the remaining square roots, $K=(L+\sqrt{a(1+z)})^2$ is concave in
$z$. Thus no maximizer has two unequal positive entries. A uniform distribution on its
support gives the right side.

At $n=1,2$, take $k=\lfloor D\rfloor$ and $\lambda=\ln(1+\frac{1}{k})$ and drop the cap
$V$ on the right of Eq.~\eqref{envelope}. The maximum occurs at the two adjacent
integers $k,k+1$. Equation~\eqref{boxbudget} therefore gives the linear interpolation of
consecutive logarithms at $D$. The two upper bounds per collection are $B$ and
$\frac{3\ln 6+\ln 7}{4}$, respectively, both sufficient for Eq.~\eqref{bound}.

This interpolation alone fails at $n=3$. Give ranks 16 and 15 probabilities
$\frac{5}{8}$ and $\frac{3}{8}$. Their mean is $\frac{125}{8}=D$, yet their mean log
rank exceeds $3c$ since $15^3 \cdot 2^{20}>3^{20}$. These abstract numbers suffice to
show why we need more than a mean bound. The two ordered kernels must each sum to one on
their own inputs.

For long collections let $\mathcal{N}(a)$ be the $2^n$ survivor words obtained by
orienting $a$. Define
\begin{equation}\label{effective}
  \mathcal{M} = \sum_a p(a) \sum_s \max_{x \in \mathcal{N}(a)} b_s(x).
\end{equation}
For a binary report $\mathcal{M} \leq 2$. In fact we allow $\mathcal{M} \leq 2.006$ for
$n \geq 26$. To interpret this parameter, write $O$ for the orientation bits, independent
of $A$, and $x_a(o)$ for the resulting word. The transition probabilities from $O$ to
$(A,S)$ are $p(a)b_s(x_a(o))$. Taking the maximum over $o$ at every output shows that
$\ln\mathcal{M}$ is the maximal leakage of this auxiliary classical channel~\cite{r19}.
This observation does not give Bob the pair labels.

\textbf{Lengths 26 through 109.} Put $L=\frac{431}{500}$, $T=\frac{509}{500}$,
$z=\min(\frac{V}{D},\frac{1}{L})$ and $f(V)=[T+\ln z-L z]_+$, where $[x]_+=\max(0,x)$.
Take $\lambda=\frac{L}{D}$ in Eq.~\eqref{envelope} and allow positive real support
sizes. The maximum is attained at $D z$, so $Y \leq L+\ln D-T+\mathbb{E} f(V)$.

In the nonnegative last term replace each $b_s(x)$ by its maximum over $\mathcal{N}(a)$
at the given pair word. At fixed pairs, report and reply, the remaining average is over
fair orientations. If $j$ cuts have a singleton side, the numbers on sides of size three
and four are independent binomial variables with sizes $n-j$ and $j$ and parameter
$\frac{1}{2}$. Maximizing over the shape of the cut tuple gives
\begin{equation}\label{quota}
  \Delta \geq T-L-\mathcal{M} \max_{0\leq j\leq n}
    \frac{1}{d} \sum_{i=0}^{n-j} \sum_{k=0}^j
    \binom{n-j}{i}\binom{j}{k} f(2^{n-j-i+2k}3^i).
\end{equation}
All 84 lengths are checked at these same constants. The least lower bound per flag
exceeds $0.00080078$. If $\frac{V}{D}<\frac{1}{2}$ the reward vanishes, since the
untruncated function is increasing up to $z=\frac{1}{L}$ and negative at $\frac{1}{2}$.
Otherwise round the reward up to a multiple of $10^{-12}$ using the log enclosure in
Appendix B.

\textbf{Lengths at least 110.} Put $p_s(a)=\mathbb{E}[b_s(X) \mid A=a]$. For comparison,
choose $s$ with these probabilities independently of orientation given $a$, and keep
$q_s$ unchanged. The comparison and actual laws have identical $(A,S,R)$ marginals. The
density of the actual law relative to the comparison is $\frac{b_s(X)}{p_s(A)}$ on its
support. Its mean squared deviation from one under the comparison is
\begin{equation}\label{chisq}
  \chi = \sum_a p(a) \sum_{s:p_s(a)>0}
    \frac{\operatorname{Var}_{X \mid a} b_s(X)}{p_s(a)}
    \leq \mathcal{M}-1,
\end{equation}
using $b_s^2 \leq b_s\max_{x \in \mathcal{N}(a)} b_s(x)$. A zero average gives zero
maximum.

Let $\alpha=\frac{\ln(\frac{3}{2})}{2}$, $\beta=\ln 2$ and $J=\mathbb{E} j$. At fixed
$a,s,r$ the comparison mean and variance of $\ln V$ are $n B-j\alpha$ and
$n\alpha^2+j(\beta^2-\alpha^2)$. Center $\ln V$ at this conditional mean and apply
Cauchy--Schwarz to its product with the density minus one. This yields
\begin{equation}\label{variance}
  Y \leq \mathbb{E}_{\mathrm{actual}}\ln V
    \leq n B-\alpha J+\sqrt{\chi\bigl[n\alpha^2+(\beta^2-\alpha^2)J\bigr]}.
\end{equation}
With $g=\ln(\frac{5}{2})-\frac{1}{1250}-B>0$, reaching the bound in Eq.~\eqref{bound}
would require
\begin{equation}
  \chi \geq \frac{(n g+\alpha J)^2}{n\alpha^2+(\beta^2-\alpha^2)J}
       \geq n\left(\frac{g}{\alpha}\right)^2 .
\end{equation}
The last inequality follows by expansion and $2\alpha^3>(\beta^2-\alpha^2)g$. At
$n \geq 110$ the right side exceeds 1.006, contradicting Eq.~\eqref{chisq}.

\subsection{Two answers on the same survivor word}\label{paired}

It remains to treat $3 \leq n \leq 25$. Draw two hypothetical replies independently from
$\mu_0$ and $\mu_1$. Each reply retains its own conditional law in Eq.~\eqref{prelaw}.
There need not be a single pair word compatible with both replies. We use the two
replies together only to evaluate a sum of bounds. Conditioning the physical entropy on
a second, unannounced cut drawn from the actual pair word could reveal additional
information.

Assign a pair of replies the cost
\begin{equation}\label{cost}
  \mathcal{L} = 1+\frac{1}{d} \sum_{s,\text{side words}} t(\ln D-1-H(u)),
\end{equation}
using Eq.~\eqref{cell} on each box of each reply. Its mean is at most $\Delta$, since
the true cell masses sum to one and $Y \leq \mathbb{E} H(u)$. No normalization is
asserted at an individual reply pair.

Choose a positive function $w(x)$ on all words, common to the two replies but allowed to
depend on the pair of cut tuples. In each box divide the words into groups $B_j$ of
constant value $w_j$. Set $a_j=\frac{\lvert B_j\rvert}{D}$ and
$p_j=\sum_{x \in B_j} h_x$. For $p \geq 0$, $a,w>0$, put
\begin{equation}\label{function}
  F(p,a,w) =
    \begin{cases}
      \frac{p}{w} & p\leq w a \\
      a\exp\left(1-\frac{w a}{p}\right) & p>w a
    \end{cases}.
\end{equation}
We claim
\begin{equation}\label{prices}
  \mathcal{L} \geq 1-\mathbb{E}_{\mathrm{unif}}\,w
    - \frac{1}{d} \sum_{s,\text{side words}}
      \left[\ln \sum_j F(p_j,a_j,w_j)\right]_+ ,
\end{equation}
where the uniform expectation is over all $5^n$ survivor words, independently of their
actual probabilities.

For a single box add $\sum_x\frac{w(x)b_s(x)}{D}$ to the corresponding summand
$t(\ln D-1-H(u))$ in Eq.~\eqref{cost}. After dropping nonnegative additions on $h_x=0$,
the result is
\begin{equation}
  t \sum_{x:u_x>0} u_x \ln \frac{u_x}{v_x}, \quad
  v_x = \frac{1}{D} \exp\left(1-\frac{w(x)}{D h_x}\right)
\end{equation}
for $t>0$, with $v_x=0$ at zero $h_x$. By log-sum and $0 \leq t \leq 1$ this is at least
$-[\ln\sum_x v_x]_+$. A null cell satisfies the same lower bound.

At $a=\frac{1}{D}$, $F(h_x,a,w(x))$ dominates $v_x$ by $\exp(1-y)\leq\frac{1}{y}$ for
$y>0$. The two branches of $F$ match in value and first derivative at $p=w a$. Above
this point the second derivative has the sign of $w a-2p$, so $F$ is concave in $p$. It
is homogeneous of degree one in $(p,a)$. Jensen's inequality within each group therefore
gives $\sum_x v_x \leq \sum_j F(p_j,a_j,w_j)$. The total addition over both partitions,
divided by $d$, is exactly $\mathbb{E}_{\mathrm{unif}} w$ by $b_0(x)+b_1(x)=1$ and
$d D=5^n$. This proves Eq.~\eqref{prices}.

Appendix B supplies a positive function for every pair of cut tuples. Its exhaustive
bound on Eq.~\eqref{prices} is greater than $\frac{n}{1250}$. The two hardest balanced
patterns need prices on joint word classes. In the remaining exceptional patterns we use
the common endpoint marginal across side words, which follows from Eq.~\eqref{prelaw}.
Taking the mean over reply pairs proves Theorem 3.
\end{proof}

\section{Discussion}\label{discussion}

The measurements compared in this paper need not preserve the same row. For instance,
let $n=2$, take the syndrome $M=(1,0)$, choose small sides $\{0\}$ and $\{0,1\}$ and
prepare uniform crossing pairs. At loss $(4,4)$ both possible survivors $(0,0)$ and
$(0,1)$ have syndrome zero. This row stays intact. Theorem 1 bounds the average over all
rows even when Alice can redesign her reply for each syndrome.

The two positive examples exploit a different freedom. At three blocks the mixtures for
Bob's two signs give the same law of pairs after averaging over both the table index and
the permutations. Their conditional reply laws differ. For the deterministic projection
a rare event changes which conditional distribution she uses. In both examples the first
measurement leaves many survivor words coherent. The small excess is evidence of a
strict separation, with no claim of a practical rate improvement.

The length in Theorem 2 is sufficient. Shorter deterministic examples, including one
with 999,424 blocks, are described in the
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/damping/sign-words.md}{companion
calculations}~\cite{r9}. The minimum length for such a projection remains open. So does
the question whether a stochastic first measurement can improve on $2B$ with just two
blocks. Theorem 3 sets an upper limit for a different comparison, with three rails. It
leaves a gap of more than $0.000019$ nats per saved block to that target. One can
instead change the alphabet, the receiver basis or the order of the messages. Only the
first of these changes is studied in the larger-alphabet proofs in the accompanying
record.

\section*{Computational methods and availability}\label{availability}

The proofs use finite integer and rational inequalities with one-sided bounds on
transcendental functions. Decimal parameters in an inequality are exact rationals.
Rounded diagnostics play no role in deciding its sign. Searches were used to choose
parameters. Verifying the claims requires no optimization, random sampling or
experimental data.

The six linked Python programs are fixed at the public source revision in
Ref.~\cite{r9}. Each is self-contained. Use Python 3.12 or later with assertions
enabled. From the directory containing the programs run each as \code{python3 -IBS}
followed by its filename. For the score table append \code{-{}-groups} to the threshold
command.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}p{.235\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Program and check \\
\midrule
Theorem 1 &
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/density.py}{\code{density.py}}
  checks the endpoints and tail. At the junction
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/line_price.py}{\code{line\_price.py}}
  checks $2 \cdot 4^5$ weighted cycles. \\
Three blocks &
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/gain.py}{\code{gain.py}}
  tests the common prior, gain and reversed sign.
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/second_gain.py}{\code{second\_gain.py}}
  enumerates the permutations and sums the row ratios. \\
Theorem 2 &
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/threshold.py}{\code{threshold.py}}
  checks the signed laws, moments, 181 score bins, two outcomes and finite
  concentration estimate. \\
Theorem 3 &
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/one_bit.py}{\code{one\_bit.py}}
  checks both cut shapes across the length ranges. Compare
  \hyperref[cases-b]{Table~\ref*{cases-b}} and Appendix C. \\
\bottomrule
\end{tabularx}
\end{center}

A check of the finite inequalities presupposes the reductions in the proofs. In
particular the programs alone cannot justify replacing the true probability law by a
hypothetical reply law in Section~\ref{hypothetical}.

\section*{Author contributions and AI use disclosure}\label{disclosure}

Chris Hadad selected the physical problem, directed the research, set the verification
and disclosure requirements and commissioned the manuscript and its revision. OpenAI
Codex, primarily GPT-6.3 Astra, developed the mathematical arguments and measurement
protocols, investigated the literature, selected parameters, wrote and tested the
software, and drafted and typeset the paper. Separate AI sessions reconstructed
calculations and examined the proofs. Some shared inputs, constructions or proof
strategies. These checks can share errors. No independent human verification, external
peer review, formal certification or laboratory implementation is claimed.

\clearpage
\appendix

\section{Arithmetic for the nonlinear construction}\label{appendix-a}

This appendix derives the bounds in Eq.~\eqref{numerical}. We need the scores on the
selected events, where estimates that hold only before selection can give the wrong
sign.

\subsection{Overlap of the two signs}\label{ambiguity}

Let $\lambda=\frac{F_+}{F_+ + F_-}$ on a pair word. Expanding the log of the mixture
gives
\begin{equation}
  -F\ln F = -\frac{1}{2}\sum_{\sigma \in \{+,-\}} F_\sigma \ln F_\sigma
    + F\ln 2-F h(\lambda).
\end{equation}
For $0 \leq u \leq 1$ one has $h(u) \leq 2\ln 2\sqrt{u(1-u)}$. To prove it put
$u=\frac{1+\tanh x}{2}$ with $x \geq 0$ by symmetry. Then $\cosh(x)h(u)$ has derivative
$\sinh(x)\ln(2\cosh x)-x\cosh x \leq 0$. Indeed, $x\coth x-\ln(2\cosh x)$ decreases to
zero by $\tanh x \leq x$. Use continuity at the endpoints.

It follows that $F h(\lambda) \leq (\ln 2)\sqrt{F_+ F_-}$. By the swap symmetry within a
bin, and $\sqrt{1-r}\leq 1-\frac{r}{2}$, the contribution of $-F\ln F$ to
Eq.~\eqref{single} is bounded below by
\begin{equation}\label{overlap}
  -\mathbb{E}_0 \bigl[\mathbf{1}_{\mathcal{A}_j} F_+\ln F_+\bigr] + p_j\ln 2
    -(\ln 2)\,\mathbb{E}_0
      \left[\mathbf{1}_{\mathcal{A}_j}\prod_i
        \left(1-t^2 \frac{V_i^2}{2}\right)\right].
\end{equation}
The last term charges for the unresolved sign on the selected histories.

\subsection{A tilt of the reference rows}\label{tilt}

For triple $i$ put $Z_i=\prod_{k=1}^3 f(E_{i k})$ on three neutral cuts and $Z_i=0$
otherwise. Each $E_{i k}$ is a lost site. A nonzero $Z_i$ forces all three survivors
onto small sides and then $Z_i=V_i$. In particular $U_i Z_i=0$. Set
\begin{equation}\label{tiltformula}
  z = \frac{1-w}{27}, \quad \gamma = \frac{19}{100}, \quad
  y = \frac{\gamma\left(\sum_i Z_i\right)^2}{m z}, \quad
  \varphi = y-\frac{y^{81}}{81!}.
\end{equation}
This is a function of a reference row, invariant under the swap. It requires no
measurement of the losses.

Write $P_{80}$ for the exponential series through degree 80. Integrating
$1-(\ln P_{80})'=\frac{y^{80}}{80!P_{80}(y)}$ from zero gives
$\exp(\varphi) \leq P_{80}(y)$. Under $B_0$, $Z_i$ has mass $\frac{z}{2}$ at each sign
since the three lost marks must all be nonzero. An upper bound for the moment-generating
series of their sum under $P_0$, coefficient by coefficient, is
$\exp(\lceil m z\rceil(\cosh u-1))$. This follows from $1+a \leq \exp(a)$ coefficientwise
for a series $a$ with nonnegative coefficients and zero constant.

Now use the density $F_+$ on $P_0$ and condition on the \emph{entire} vector of the
$U_i$. Write $a_v$ for the one-triple probability of $U=v$ under this density, the same
as under $B_+$ by the pair identity. At zeros of the vector the $Z_i$ are conditionally
independent with probabilities $\frac{z(1 \pm t)}{2a_0}$ at $\pm 1$. Elsewhere they
vanish. The moment-generating series of their sum is therefore bounded coefficientwise
by
\begin{equation}
  \exp\left(\left\lceil\frac{m z}{a_0}\right\rceil(\cosh u-1)
    + \left\lceil\frac{m z t}{a_0}\right\rceil \sinh u\right).
\end{equation}
Both terms in the exponent have nonnegative coefficients. The bound holds even when
there are fewer than $m$ opportunities to see a mark.

For $\exp(A(\cosh u-1)+B'\sinh u)$ let $R_j$ denote its $j$th derivative at zero.
Differentiation gives
\begin{equation}\label{moments}
  R_0 = 1, \quad
  R_j = \sum_{i=1}^j \binom{j-1}{i-1}R_{j-i}\,c_i, \quad
  c_i =
    \begin{cases}
      A  & i\text{ even} \\
      B' & i\text{ odd}
    \end{cases}.
\end{equation}
With the first pair of coefficients $(\lceil m z\rceil,0)$ this gives
\begin{equation}
  N = \mathbb{E}_0 \exp(\varphi)
    \leq N_\ast = \sum_{k=0}^{80}
    \frac{\left(\frac{\gamma}{m z}\right)^k R_{2k}}{k!} < 1.3 .
\end{equation}
With the second pair,
$\tau=\frac{\left(\frac{\gamma}{m z}\right)^{81} R_{162}}{81!}<10^{-15}$ bounds the
conditional mean of $\frac{y^{81}}{81!}$. This conditional control allows a deduction of
$\tau p_j$ in each bin even after selection.

\subsection{Reduction to four polynomial powers}\label{powers}

Define the two coefficient arrays
\begin{equation}\label{coefarrays}
  \begin{aligned}
    A_l(s) &= [x^s]\left(\sum_{v=-1}^1 a_v x^v\right)^l, \\
    M_l(s) &= [x^s]\left(\sum_{v=-1}^1 b_v x^v\right)^l, \quad
    b_v = \mathbb{E}_{B_0} \left[\mathbf{1}_{U=v}
      \left(1-t^2\frac{V^2}{2}\right)\right].
  \end{aligned}
\end{equation}
The second array has total mass at most one. With $L_1$ the log box size on one triple,
put
\begin{equation}\label{stepscore}
  d_v = \mathbb{E}_{B_0}
    \bigl[\mathbf{1}_{U=v}(1+t V)(L_1-\ln(1+t V))\bigr]
    -\mathbb{E}_{B_+}\bigl[\mathbf{1}_{U=v} L_1\bigr].
\end{equation}
The constant $3\ln 2$ in $L_1$ cancels at every $v$ by the pair identity. The rest is
the number of large survivor sides times $\ln(\frac{3}{2})$. Neutral permutations and
even numbers of mark swaps preserve these quantities. Thus it suffices to use one
neutral cut triple and one split triple of each sign, with their respective masses in
Eq.~\eqref{laws}. For each enumerate $6^3 \cdot 2^3=1728$ equally likely choices of
pairs and orientations.

At each integer $s$ form
\begin{equation}\label{score}
  \begin{aligned}
    T(s) &= m \sum_{v=-1}^1 d_v A_{m-1}(s-v)
      +(\ln 2-\ln N_\ast-\tau) A_m(s) -(\ln 2) M_m(s) \\
      &\quad +\gamma \bigl[A_{m-1}(s)+(m-1)z t^2 A_{m-2}(s)\bigr].
  \end{aligned}
\end{equation}
Here the first term singles out one triple in each log sum. The last line expands the
square in $y$. Under the density $F_+$ the first two moments of a single $Z_i$ are
$z t,z$, and every nonzero factor forces $U_i=0$. This gives the diagonal and
off-diagonal terms shown.

For $J_j=\{s:\left\lfloor\frac{\lvert s\rvert+250}{500}\right\rfloor=j\}$ we obtain
\begin{equation}\label{groupbound}
  p_j = \sum_{s \in J_j} A_m(s), \quad
  W_j \geq \sum_{s \in J_j} T(s).
\end{equation}
The swap yielding Eq.~\eqref{overlap} and the use of $F_+$ in the tilt term require
combining \emph{both} signs of the sum. Equation~\eqref{groupbound} is a statement about
bins.

\subsection{Directed evaluation}\label{rounded}

We give details of the finite calculation in
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/threshold.py}{\code{threshold.py}}.
Use exact rationals and outward bounds on the grid with denominator $Q=10^{52}$. Reduce
positive logarithm arguments by reciprocation and powers of two to $1 \leq r \leq 2$. For
$x=\frac{r-1}{r+1}$ use
\begin{equation}\label{oddlog}
  0 \leq \ln r - 2 \sum_{k=0}^{60} \frac{x^{2k+1}}{2k+1}
    \leq \frac{2x^{123}}{123(1-x^2)}.
\end{equation}
The bound sums a geometric series for the omitted powers. Reverse endpoints on negation.
Round the $d_v$ down after summing and multiply by the upper probability endpoint when a
lower coefficient is negative.

For $P_j=[x^j](\frac{a}{x}+b+c x)^l$, differentiation gives the positive-index ratios
\begin{equation}
  r_j = \frac{P_j}{P_{j-1}} =
    \frac{(l-j+1)c}{j b+(l+j+1)a\,r_{j+1}}.
\end{equation}
Start at $j=190\,000$ with lower bound zero and upper bound obtained by dropping the
last denominator term. Recurse downwards with reversed endpoints in the denominator.
Multiply the resulting intervals from the center outwards for $\frac{P_j}{P_0}$, also
exchanging $a,c$ for the negative indices.

Normalize using all ratios through $C=168\,000$ on each side. To bound each missing tail
under the normalized law, put $r=\frac{1001}{1000}$ and
$g_\pm=\frac{a r^{\mp 1}+b+c r^{\pm 1}}{a+b+c}$. In the four powers the calculation
checks
\begin{equation}
  l(g_\pm-1)-C \cdot 0.0009995 < -112 .
\end{equation}
Indeed the log of each tail probability is at most $l\ln g_\pm-C\ln r$, and
$\ln r\geq 0.001-\frac{0.001^2}{2}$. The combined tail is less than
$2(\frac{3}{8})^{112}<10^{-46}$. Multiply lower normalized probabilities by
$1-10^{-46}$. For the overlap only an upper bound is needed. Restore its mass
$(a+b+c)^l$ by repeated squaring rounded up. The retained scores $0 \leq j \leq 180$ end
at $\lvert s\rvert=90\,249$. Larger magnitudes force the no outcome.

Sum the bounds for Eq.~\eqref{groupbound} using the $Q^2$ denominator for products.
Convolve twelve copies of the nonnegative probability table, rounding outwards after
each step and accumulating every index at least 676 at that final index. A thirteenth
convolution bounds $p_{\mathrm{y}}$ from below and above. Write $q$ for its upper
endpoint. Add $6p_j$ to each $W_j$ using lower bounds. The resulting lower table is
nonnegative in every bin, so it can be combined with the lower twelve-group table.
Multiply by thirteen and subtract $13 \cdot 6q$. Finally,
\begin{equation}
  -h(p_{\mathrm{y}}) \geq p_{\mathrm{y}}\ln p_{\mathrm{y}}-p_{\mathrm{y}}
    \geq q\ln q-q ,
\end{equation}
since the last function is decreasing up to one. This gives the two probability
endpoints and the lower gain in Eq.~\eqref{numerical}.

\section{Finite bounds for binary reports}\label{appendix-b}

For each pair of hypothetical replies and each $3 \leq n \leq 25$ we give a lower bound on
$\mathcal{L}$ in Eq.~\eqref{cost} exceeding $\frac{n}{1250}$. The families below
successively treat the patterns left over from the previous bound. All the tests are
inequalities for \emph{every} choice of the pre-report laws in Eq.~\eqref{prelaw}. In
particular, no discretization of an unknown probability distribution is used.

\subsection{Prices determined by box volumes}\label{layers-b}

Assign each box $B$ a level $0 \leq t_B<1$, distinct from its cell probability factor $t$
in Eq.~\eqref{cell}. If $B_s(x)$ denotes the box of reply $s$ containing $x$, use the
common price
\begin{equation}
  w(x) = 1-\min\bigl(t_{B_0(x)},t_{B_1(x)}\bigr).
\end{equation}
To upper bound the logarithmic subtraction for a box, decrease all its prices to $1-t_B$
and combine the groups using concavity and homogeneity in Eq.~\eqref{function}. With
$\lambda=\frac{V}{D}$ the resulting bound is $[\ln F(1,\lambda,1-t_B)]_+$. At
$\lambda<1$ it vanishes whenever
\begin{equation}\label{free}
  t_B \leq \min\left(1,1-\frac{1+\ln\lambda}{\lambda}\right),
\end{equation}
by the exponential branch of $F$. For $\lambda \geq 1$ charge at most $-\ln(1-t_B)$,
using $F(p,a,w)\leq\frac{p}{w}$. Call these two kinds of boxes small and large.

Take $G=65\,536$. In each layer $j=1,\ldots,G-1$ select a set of boxes from each reply.
A small box is eligible up to the integer part of $G$ times the right side of
Eq.~\eqref{free}. A large box may be selected in any layer. A box selected $k$ times
receives level $\frac{k}{G}$. On a word the smaller level is at least the number of
simultaneous selections divided by $G$. For a large box, integrating $\frac{1}{1-t}$ up
to $\frac{k}{G}$ with right endpoints gives an upper bound on the charge of
$\sum_{j=1}^k \frac{1}{G-j}$. Moving to the actual $k$ selected indices only increases
this upper bound. Thus nesting is unnecessary.

If $m$ words are covered in both replies and $c$ large boxes are selected in total,
layer $j$ contributes at least
\begin{equation}\label{layerprice}
  \frac{m}{5^n G}-\frac{c}{2^n(G-j)}.
\end{equation}
For fixed selections on an interval $(a,b]$ and $m>0$, sum from $a+1$ through
\begin{equation}
  \min\left(b,\left\lfloor G-\frac{G c\,5^n}{2^n m}\right\rfloor\right).
\end{equation}
Round each $\frac{1}{G-j}$ up to a multiple of $10^{-18}$ and use zero if this sum is
negative or empty. For $m \leq 0$ use zero. Skipping any such interval is feasible. All
resulting sums are integer multiples of $\frac{1}{10^n G\cdot 10^{18}}$.

\subsection{Enumeration and counts}\label{counts-b}

\textbf{Marginal counts.} By exchange take $0 \leq i \leq j \leq n$ singleton cuts in the
respective replies. In the first reply the volume $4^{i-a} 2^b 3^{n-i-b}$ occurs with
multiplicity $\binom{i}{a}\binom{n-i}{b}$ for $0 \leq a \leq i$, $0 \leq b \leq n-i$, adding
multiplicities in case of equality. Use the same formula with $j$ in the second. Select
all eligible small boxes. Select large ones through layer
$\left\lfloor G(1-\frac{1}{\lambda})\right\rfloor$. Split at all selection changes. In
Eq.~\eqref{layerprice} use as $m$ the sum of both selected volumes minus $5^n$, a lower
bound on the intersection. A strict pass settles all reply pairs with these counts.

\textbf{Joint counts.} For each remaining $(i,j)$ record at each position the two
smaller side sizes $a,b$ and their intersection size $h$. The following digits specify
all possibilities, up to relabeling of sites.
\begin{table}[H]
\centering
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccccccccc@{}}
\toprule
Digit & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule
$a$ & 1 & 1 & 1 & 1 & 2 & 2 & 2 & 2 & 2 \\
$b$ & 1 & 1 & 2 & 2 & 1 & 1 & 2 & 2 & 2 \\
$h$ & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 2 \\
\bottomrule
\end{tabular}
\small
\caption{%
  Local intersection types for the two replies. Each digit describes one position.}
\label{types}
\end{table}

For $\max(0,i+j-n) \leq k \leq i$ singleton positions in common, enumerate all
nondecreasing strings within the four successive digit blocks $01$, $23$, $45$, $678$
with lengths $k,i-k,j-k,n-i-j+k$. This uses only permutations of the positions. At each
digit, membership in neither, just the first, just the second or both small sides has
counts $5-a-b+h,a-h,b-h,h$. Multiply across positions, keeping both box volumes as
indices. The resulting table counts all $5^n$ words.

Split the layers at changes of the eligible small boxes, selecting all of them. For each
interval try every upper tail of the large volumes independently on each reply,
including the empty tail. Sum the simultaneous word counts from the joint table and the
paid multiplicities from the marginal counts. Use the largest interval bound from
Eq.~\eqref{layerprice}. Intervals above the last free layer can be skipped. The
calculation may stop once its integer score is at least $1.02$ times the least integer
strictly exceeding $\frac{n}{1250}$ in the stated units. Unused layers give zero.

\textbf{Additional selections.} For the twelve patterns in Appendix C, group equal
digits in ascending order. For each run of length $r$ record the count
$u \in \{0,\ldots,r\}$ of small sides in a box. Index the vectors of these counts from
zero in lexicographic order, last coordinate fastest. A box class has multiplicity
$\prod\binom{r}{u}$ and volume $\prod a^u(5-a)^{r-u}$, since $a=b$ in these patterns. To
count the joint words for vectors $(u)$ and $(v)$, multiply over runs the coefficients
\begin{equation}
  [X^u Y^v]\bigl(5-a-b+h+(a-h)X+(b-h)Y+h X Y\bigr)^r .
\end{equation}
For each interval $(a',b']$ of constant free selection use the sixteen subintervals with
endpoints $a'+\left\lfloor(b'-a')\frac{l}{16}\right\rfloor$ for $0 \leq l \leq 16$. In
each subinterval, try zero and every listed integer mask. Bit $j$, counting from the
least significant bit at zero, selects class $j$ if large. Use the same mask on both
replies and retain all eligible small boxes. Take the largest bound for each subinterval
and sum. The masks need only witness the claimed inequality.

\subsection{Prices on whole words for two four-flag patterns}\label{four-b}

For $6667$ and $6668$ let $x,y$ count memberships in the two small sides over the first
three positions. At the fourth, let $d',e'$ be zero on a small side and one on a large
side. If the final intersection is $h$, the number of words of type $g=(x,y,d',e')$ is
\begin{equation}\label{countfour}
  M_g = \binom{3}{x}\binom{3-x}{y}\,2^{x+y} L_{d' e'}, \quad
  L = \begin{pmatrix}
        h   & 2-h \\
        2-h & 1+h
      \end{pmatrix}.
\end{equation}
Omit zero counts. Index the prices by the lexicographically earlier of $g$ and
$(y,x,e',d')$, in increasing order without repetitions. Divide the entries in Appendix C
by $1000$. The uniform mean in Eq.~\eqref{prices} is $\frac{1}{625}\sum_g M_g w_g$.

A specified first-reply box with $x,d'$ has groups indexed by $y,e'$ in increasing
lexicographic order. Each group contains $\frac{M_g}{\binom{3}{x}}$ words by symmetry of
the first three positions, so its argument $a$ in $F$ is
$\frac{16M_g}{625\binom{3}{x}}$. Its mass is unknown. To bound $F$ from above as a
function of that mass, take the tangent at $p$ from the row $(x,d')$ in Appendix C,
dividing by $10\,000$. On the linear branch the intercept and slope are zero and
$\frac{1}{w}$. On the other branch put $z=1-w\frac{a}{p}$. The intercept and slope are
\begin{equation}\label{tangent}
  a z \exp z, \quad \frac{a(1-z)\exp z}{p}.
\end{equation}
Both are nonnegative. Use the exponential series through degree fourteen plus
$\frac{3}{15!}$ for $0 \leq z \leq 1$. An upper bound $f$ on the sum in a box is the sum
of the intercepts plus the largest slope, since the unknown masses sum to one. Subtract
$\binom{3}{x}\frac{[f-1]_+}{8}$ for each $(x,d')$, using $\ln f \leq f-1$ and exchange of
replies. After division by four the two bounds on $\mathcal{L}$ per flag exceed
$0.002275$ and $0.002983$ nats, respectively.

\subsection{A marginal shared by several boxes}\label{singleton-b}

The remaining 35 patterns have $3 \leq n \leq 5$ and consist of digit 0 or 4 followed by
digits in $678$. At digit 0 the two cuts isolate different sites. Distinguish both
sites, each of which belongs to the side of size $b=4$ in the opposite reply. At digit 4
distinguish only the isolated site, on the side of size $b=3$ in the opposite reply.
Give words containing a distinguished site in this position price $w=\frac{7}{8}$ and
all others price one. The gain in $1-\mathbb{E}_{\mathrm{unif}} w$ is $\frac{1-w}{5}$
per distinguished site.

Fix one such site $z$ in position $l$ and let $s$ denote the \emph{opposite} reply.
Conditional on this reply in the hypothetical experiment and the side of size $b$, the
probability that $X_l=z$ is
\begin{equation}\label{markedsite}
  p_z = \sum_{a:z \in a_l} \pi_{s,r_s}(a).
\end{equation}
Indeed, once the side is fixed each pair has just one endpoint there. Before fixing the
side the survivor probability is $\frac{p_z}{2}$. Equation~\eqref{prelaw} makes $p_z$
the same for all choices of the \emph{other} sides, even for correlated pairs.

Let $a_i=\frac{2^{n-1-i} 3^i}{D}$ and $m_i=\binom{n-1}{i}$ for $i=0,\ldots,n-1$. Group
the other $b-1$ sites on the opposite side together. The subtraction in
Eq.~\eqref{prices} for this distinguished site, including both the singleton and the
opposite side, is at most
\begin{equation}\label{named}
  \frac{1}{d} \sum_i m_i \bigl([F(1,a_i,w)-1]_+
    +[F(p_z,a_i,w)+F(1-p_z,(b-1)a_i,1)-1]_+\bigr).
\end{equation}
This uses $\ln f \leq f-1$. At digit 0 the two sites affect disjoint boxes in each reply.
In all untouched boxes the subtraction is zero.

The expression inside the second positive part is nondecreasing in $i$, since $F$ is
nondecreasing in its second argument. Its positive indices form a tail. For each
possible initial index $k$, sum over $i \geq k$ the weighted tangent bounds to the two
functions of $p_z$, using the listed point $p$ and its complement, respectively. The
resulting affine function is largest at zero or one. Take the largest of these bounds
over all tails, including zero for the empty tail. For the first term of
Eq.~\eqref{named} the evaluation point is one. On the exponential branch the tangent at
$p$ evaluated at $y$ has multiplier $1+(y-p)w\frac{a}{p^2}\geq 0$. Use the Taylor
polynomial through degree twelve plus $2\frac{z^{13}}{13!}$ for $\exp z$ on the unit
interval, bounding the tail by a geometric series. These upper bounds remain valid at
both endpoints of the mass interval.

\subsection{Precision and coverage}\label{coverage}

For $1 \leq r \leq 3$ put $z=\frac{r-1}{r+1}$. Use the lower bound
\begin{equation}
  \ell(r) = \frac{2}{10^{24}} \sum_{k=0}^{29}
    \left\lfloor\frac{10^{24} z^{2k+1}}{2k+1}\right\rfloor .
\end{equation}
The error is at most $60\cdot 10^{-24}+\frac{8}{3\cdot 61\cdot 2^{61}}<10^{-16}$ by
$z\leq\frac{1}{2}$. Write $u(r)=\ell(r)+10^{-16}$. In Eq.~\eqref{free} use
$\ell(\frac{1}{\lambda})$ for $\frac{1}{\lambda}\leq 3$, and all used layers for
$\frac{1}{\lambda}>3$ since $e<3$. For Eq.~\eqref{quota} take $u(r)$ at $r \geq 1$ and
$-\ell(\frac{1}{r})$ below one. The same enclosures give the endpoint comparisons at
$n=1,2$, the variance estimates and the rate conversions. In particular
$\frac{\ell(3)}{3u(2)}>0.52832083$.

\begin{table}[H]
\centering
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & Pairs & Settled & Patterns & Masks & Words & Sites & Minimum \\
\midrule
3--5 & 46 & 31 & 295 & 0 & 2 & 35 & 803939 \\
6--11 & 308 & 289 & 1495 & 12 & 0 & 0 & 800872 \\
12--25 & 2912 & 2895 & 3446 & 0 & 0 & 0 & 808738 \\
\midrule
Total & 3266 & 3215 & 5236 & 12 & 2 & 35 & 800872 \\
\bottomrule
\end{tabular}
\small
\caption{%
  Counts from
  \href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/one_bit.py}{\code{one\_bit.py}}.
  Pairs count the possible singleton counts $(i,j)$ and settled counts those handled by
  the marginal bound. Patterns count joint tests, including all three special
  treatments. The last column rounds the least proved deficit per flag down in units of
  $10^{-9}$ nats.}
\label{cases-b}
\end{table}

The ordinary joint count suffices in $5187$ of $5236$ patterns tested. The other 49 use
the three refinements above. The minimum in Eq.~\eqref{quota} for lengths 26 through 109
rounds down to $800781$ in the same units. All bounds exceed the required $800000$.

\section{Numerical witnesses for Appendix B}\label{appendix-c}

The following tables give all the extra selections, prices and points used by
\href{https://github.com/chris-hadad/two-way-quantum-communication/blob/5dad2b6fdbfe84dad82288af8640d1567901ac0b/checks/one_bit.py}{\code{one\_bit.py}}.
Only the local patterns matter. Leading zeros in a pattern denote positions of type 0
and must be retained. The integers in the second column below are independent choices of
mask. A line break within a cell continues the list.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\toprule
Pattern & Candidate masks in decimal \\
\midrule
666668 & 4095  3971  3584  2048 \\
0666668 & 16777215  16772695  16748119  16748035  16746496  16648192 \newline
             16646144 \\
0666677 & 1073741823  1073703679  1073375999  1073375235  1073364993 \newline
             1073364992  1070612480  1070596096 \\
0666678 & 1099511627775  1099510486367  1099487417695  1099487412235 \newline
             1099486986240  1099109498880  1099108974592 \\
0666688 & 1073741823  1073703647  1073703503  1073375823  1073375311 \newline
             1073365065  1073364992  1070612480  1070596096 \\
0666777 & 4294967295  4294892415  4293712767  4293707777  4293689344 \newline
             4274552832  4274520064 \\
0666778 & 21847  283991  292831  292863  17070079 \\
6666678 & 16771119  16678914  16678912  15204352 \\
6666688 & 261431  261383  256006  256000  212992 \\
666666688 & 16771135  16728071  16728064  16384000 \\
666666778 & 4398027768575  4396846940171  4396846940160  4321273970688 \\
66666666788 & 6  7  23  55  63  319  447  17104895  19202047  19791871 \\
\bottomrule
\end{tabular}
\caption{%
  The twelve extra selections for the joint count. For each subinterval, compare the
  listed choices with the empty mask. A set bit can select only a large box. The masks
  need no rescaling.}
\label{extra}
\end{table}

The remaining tables specify the prices on words and the points at which to take
supporting lines. For a group with a given price these points can be chosen
independently. They need not be a probability vector. Each tangent bounds the
contribution for all possible values of the corresponding mass, including zero.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.60\linewidth}@{}}
\toprule
Pattern & Prices multiplied by $1000$ \\
\midrule
6667 & 1005  998  782  1005  1005  782  902  997  1005  782  782 \newline
             1001  997  782  782  1176  1052  1052  747  1132  902  1052 \\
6668 & 927  977  927  977  926  977  927  977  1274  1003  806  1007 \\
\bottomrule
\end{tabular}
\caption{%
  Whole-word prices in the order specified below Eq.~\eqref{countfour}. Exchange of the
  two replies gives 22 price classes for 6667 and 12 for 6668. Some prices exceed one.}
\label{scores}
\end{table}

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cll@{}}
\toprule
$(x,d')$ & Pattern 6667 & Pattern 6668 \\
\midrule
$(0,0)$ & 234  257  0  0  3088  2303  2059  2059 & 474  37  5693  3795 \\
$(0,1)$ & 0  400  0  0  2105  2689  1602  3204 & 370  2222  4444  2963 \\
$(1,0)$ & 596  570  1776  2396  2255  2407 & 1258  3861  4880 \\
$(1,1)$ & 538  1067  1100  2581  2133  2581 & 1545  6184  2270 \\
$(2,0)$ & 1758  1627  3205  3410 & 3433  6567 \\
$(2,1)$ & 1152  2212  2011  4625 & 3328  6672 \\
$(3,0)$ & 5240  4760 & 10000 \\
$(3,1)$ & 3507  6493 & 10000 \\
\bottomrule
\end{tabular}
\caption{%
  Points multiplied by $10\,000$ for the two four-flag patterns. Within each row use
  increasing $(y,e')$, omitting groups of zero size. An entry of zero uses the linear
  branch in Eq.~\eqref{function}.}
\label{points}
\end{table}

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cll@{}}
\toprule
$n$ & Opposite side $b=3$ & Opposite side $b=4$ \\
\midrule
3 & 3735  4065  5716 & 3507  4065  5716 \\
4 & 3623  3720  4774  6860 & 3248  3640  4774  6860 \\
5 & 3653  3686  4079  5667  8232 & 3256  3352  4079  5667  8232 \\
\bottomrule
\end{tabular}
\small
\caption{%
  Points multiplied by $10\,000$ for the nonempty tails in Eq.~\eqref{named}, from
  initial index $0$ to $n-1$. The empty tail has value zero.}
\label{anchors}
\end{table}

\begingroup
\small
\raggedright

\endgroup

\end{document}